\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Inn}{\operatorname{Inn}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\red}{\operatorname{red}}
\newcommand{\rot}{\operatorname{rot}}
\newcommand{\conj}{\operatorname{conj}}
\newcommand{\ab}{\operatorname{ab}}
\newcommand{\Core}{\operatorname{Core}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\inv}[1]{\overline{#1}}
\newcommand{\cost}{\lambda}
\newcommand{\problem}{\mathsf{Hit}}

\begin{document}

\title[Orbit tests in free groups]{Orbit tests and shortest automorphic images of powers in a free group}
\author{Fereydoun Memarzanjany}
\date{2 January 2027}

\begin{abstract}
Given a tuple in a free group of finite rank, we decide whether a single automorphism sends it to a tuple whose reduced spellings pass a joint regular test and contain at most a prescribed number of letters outside at most two specified generators. We obtain partial answers to Bogopolski's Problem F39(a) for subgroup targets. We recognize two classes in unknown coordinates, one with bounded common segments measured outside at most two generators, the other of finite index in a subgroup generated by powers of basis elements. For powers of a nontrivial word, a finite return formula describes the shortest successful lengths. A witness at one exponent makes the formula effective on its multiples. Computing the full profile on arbitrary inputs is equivalent to F39(a). In rank three we certify a minimum of $45m$ for inputs of length $35m$ and classify all minimizing images.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Let $F=F(X)$ be the free group on a finite basis $X=\{x_1,\dots,x_n\}$ of rank $n\ge0$. Bogopolski's Problem~F39(a)~\cite{bogopolski-list} asks for an algorithm which, given an element $u\in F$ and a finitely generated subgroup $H\le F$, decides whether there exists an automorphism $e\in\Aut(F)$ such that $e(u)\in H$. Its special case Problem~F39(b), which asks whether $H$ contains a primitive element of $F$, was solved affirmatively across all finite ranks by Clifford and Goldstein~\cite{clifford-goldstein}. See also Dicks's account~\cite[\S\S1.3--1.4]{dicks-factor}. We use theorem numbers from the cited preprints when available.

In rank two, Silva and Weil~\cite[Theorems~2.2 and~2.6]{silva-weil-orbits} already decide rational target problems, including simultaneous membership and subgroup containment. A regular test on a fixed number of separated entries splits into finitely many products of regular tests by fixing the states at the separators, so their equation method applies there too. In arbitrary rank they treat cyclic and free factor targets for a single word~\cite[Theorem~2.8]{silva-weil-orbits}, and rational targets, tuples and containment under $k$-almost bounded automorphisms~\cite[Theorems~2.9 and~2.13]{silva-weil-orbits}. In the last restriction at most one generator image may have reduced length greater than a supplied bound $k$.

We do not decide unrestricted Problem~F39(a) in rank $n\ge3$. Our purpose is twofold. First, we establish exact decision algorithms for simultaneous tuples under a single ambient automorphism when either the reduced outputs have bounded letter count outside at most two free coordinates, or the target subgroup belongs to one of two recognizable structural classes in an unknown basis. Second, we analyze the minimum reduced length of automorphic images of powers $u^m$ inside a based subgroup $H$ for all exponents $m\ge1$ at once, proving a finite return-time formula, oracle equivalence with Problem~F39(a), and an exact computer-assisted rank-three gap of $45m$ against input length $35m$ that rules out universal target-dependent additive length bounds.

\subsection{Conventions and main decision theorems}\label{subsec:statements}

Write $\Sigma_X=X\sqcup X^{-1}$ for the signed alphabet of $F$, using an overline $\inv{x}=x^{-1}$ for letter inversion and word reversal with inverted letters: if $w=z_1\cdots z_m$ ($z_k\in\Sigma_X$), then $\inv{w}=\inv{z}_m\cdots\inv{z}_1$, and the empty word $\varepsilon$ satisfies $\inv{\varepsilon}=\varepsilon$. Let $\mathcal{R}_X\subseteq\Sigma_X^*$ denote the regular language of freely reduced words over $\Sigma_X$, and write $\red(w)\in\mathcal{R}_X$ for the free reduction of $w\in\Sigma_X^*$. Throughout, elements of $F$ are identified with their unique freely reduced spellings in $\mathcal{R}_X$, and $|w|$ denotes freely reduced length over $X$. For a tuple $W=(w_1,\dots,w_s)$, we write $|W|=\sum_{r=1}^s |w_r|$ and $e(W)=(e(w_1),\dots,e(w_s))$ for $e\in\Aut(F)$.

\begin{definition}[Simultaneous based orbit membership]\label{def:hit}
Given an ordered tuple $U=(u_1,\dots,u_s)$ of elements of $F$ ($s\ge0$) and a subgroup $H=\langle h_1,\dots,h_p\rangle\le F$ specified by a finite list of generators ($p\ge0$), define the predicate
\begin{equation}\label{eq:hit-def}
  \problem(U,H)\quad\Longleftrightarrow\quad
  \exists e\in\Aut(F)\quad \forall r\in\{1,\dots,s\},\quad e(u_r)\in H.
\end{equation}
The subgroup $H$ is based at the identity, and a single automorphism $e$ must map every entry of $U$ into $H$ without entry-dependent conjugators. When $U$ generates a finitely generated subgroup $L=\langle U\rangle\le F$, $\problem(U,H)$ holds if and only if $e(L)\le H$ for some $e\in\Aut(F)$. For $s=1$, $\problem((u_1),H)$ is Bogopolski's Problem~F39(a) in finite rank~\cite{bogopolski-list}.
\end{definition}

\begin{definition}[Off-subset letter cost]\label{def:cost}
For a subset $J\subseteq X$, put $Y=X\setminus J$ and $A=F(J)$, so that $F=A*F(Y)$. For $w\in F$, let $\cost_J(w)$ denote the number of occurrences of letters of $\Sigma_Y=Y\sqcup Y^{-1}$ in the freely reduced spelling $\red(w)\in\mathcal{R}_X$. For a tuple $W=(w_1,\dots,w_s)$, set $\cost_J(W)=\sum_{r=1}^s \cost_J(w_r)$.
\end{definition}

Note that $\cost_J(w)$ counts $\Sigma_Y$-letters in $\red(w)$ before any projection erasing $J$: in $F(a,b,c)$ with $J=\{a,b\}$, the words $[a,b]^i c [a,b]^j$ ($[u,v]=u v \inv{u}\inv{v}$) have $\cost_J=1$ for all $i,j\in\ZZ$, whereas $c a \inv{c}$ is freely reduced and has $\cost_J(c a \inv{c})=2$.

To constrain all tuple entries jointly by a regular test, let $\#$ be a fresh separator symbol outside $\Sigma_X$. Encode an ordered tuple $W=(w_1,\dots,w_s)$ of freely reduced words as the separated string $\sigma_\#(W)=w_1\#w_2\#\cdots\#w_s\in(\Sigma_X\sqcup\{\#\})^*$ when $s\ge1$, and set $\sigma_\#(())=\varepsilon$ when $s=0$.

\begin{theorem}[Bounded off-subset output decision]\label{thm:bounded}
There is an algorithm which, given $n\ge0$, an ordered tuple $U=(u_1,\dots,u_s)$ of words over $\Sigma_X$, a subset $J\subseteq X$ with $|J|\le2$, an integer $B\ge0$, and a deterministic finite automaton $\mathcal{M}$ over $\Sigma_X\sqcup\{\#\}$, decides whether there exists $e\in\Aut(F)$ such that
\[
  \cost_J(e(U))\le B
  \qquad\text{and}\qquad
  \sigma_\#(\red(e(u_1)),\dots,\red(e(u_s)))\text{ is accepted by }\mathcal{M}.
\]
\end{theorem}

Theorem~\ref{thm:bounded} requires no bound on the input length of a witnessing automorphism and no restriction on how many basis rows are long: even in rank $n=6$ with $|J|=2$, all six generator images $e(x_1),\dots,e(x_6)$ may contain arbitrarily long words in $F(J)$ that cancel heavily when multiplied along $U$. This contrasts with the $k$-almost bounded setting of Silva and Weil~\cite[Theorem~2.9]{silva-weil-orbits}, where all but at most one basis image have total reduced length at most $k$.

The mechanism controlling arbitrary cancellation across repeated basis rows without losing the exact tuple of images is a general uniform row estimate valid for all ranks and all regular, factorial, inverse-closed languages of reduced words. Let $P\subseteq\mathcal{R}_X$ be a regular language containing $\varepsilon$ and closed under contiguous factors ($u v w\in P\Rightarrow v\in P$) and group-word inversion ($w\in P\Rightarrow\inv{w}\in P$). Define a \emph{$P$-piece} to be either a word belonging to $P$ or a single signed letter in $\Sigma_X$, and for $w\in\mathcal{R}_X$ let $\nu_P(w)$ denote the least number of $P$-pieces whose literal (cancellation-free) concatenation equals $w$, with $\nu_P(\varepsilon)=0$.

\begin{theorem}[Uniform row estimate preserving exact images]\label{thm:rows}
There is an algorithm which, given $n\ge0$, an ordered tuple $U=(u_1,\dots,u_s)$ in $F$, and an upper bound $q\ge1$ on the state count of a deterministic finite automaton over $\Sigma_X$ recognizing a factorial, inverse-closed language $P\subseteq\mathcal{R}_X$ with $\varepsilon\in P$, computes an integer $R\ge1$ with the following property: for every $P$ meeting that specification and every $e\in\Aut(F)$ such that $\red(e(u_r))\in P$ for all $1\le r\le s$, there exists $f\in\Aut(F)$ satisfying
\[
  f(U)=e(U)
  \qquad\text{and}\qquad
  \nu_P(\red(f(x)))\le R\quad\text{for all }x\in X.
\]
\end{theorem}

The proof of Theorem~\ref{thm:rows} in Section~\ref{sec:rows} first computes the unique least free factor $S$ of $F$ containing $\langle U\rangle$ and aligns $S$ to a coordinate factor $F(I)$, replaces the active rows by solving a bounded system of free-group equations with short seam-correction constants and mod-two parity constraints via Diekert, Guti{\'e}rrez, and Hagenah~\cite[Theorem~2]{dgh-2005}, deduces injectivity and partial-basis preservation by mod-two homology, Hopficity, and algebraic-extension finiteness, and completes the partial basis to $F$ using Puder's quotient-distance theorem~\cite[Theorem~1.1 and Remark~3.8]{puder-2014}. Once the row cost $\cost_J(f(x))$ is bounded via Theorem~\ref{thm:rows}, Section~\ref{sec:fold} establishes a multi-color relative fold test (Lemma~\ref{lem:fold}) expressing generation of $F=A*F(Y)$ as a finite disjunction of existential equation systems over $A=F(J)$ when $|J|\le2$, proving Theorem~\ref{thm:bounded}.

To turn Theorem~\ref{thm:bounded} into unconditional orbit decisions on classes of subgroup targets $H\le F$ without a user-supplied budget $B$, we measure common segments between reduced subgroup elements and basis rows.

\begin{definition}[Eligible bases, windows, and passing dimension]\label{def:window}
For $n\ge1$, an ordered free basis $b=(b_1,\dots,b_n)$ of $F$ (written in freely reduced form) is \emph{eligible} if at least one entry $b_i$ is cyclically reduced. A \emph{window} of a subgroup $H\le F$ is a word $v\in\mathcal{R}_X$ that occurs simultaneously as a contiguous factor of $\red(g)$ for some $g\in H$ and as a contiguous factor of some row $b_j$ of some eligible basis $(b_1,\dots,b_n)$ of $F$ (where the anchor index $i$ and row index $j$ may coincide or differ). For an integer $0\le d<n$, write $J_d=\{x_1,\dots,x_d\}$ (with $J_0=\varnothing$). We say that $H$ \emph{passes in dimension $d$} if there exist a marking $f\in\Aut(F)$ and an integer $K\ge0$ such that every window $v$ of $f(H)$ satisfies $\cost_{J_d}(v)\le K$.
\end{definition}

\begin{theorem}[Two decidable classes of based subgroup targets]\label{thm:sub}
Let $F=F(X)$ have finite rank $n\ge0$, and let $H=\langle h_1,\dots,h_p\rangle\le F$ be given by a finite generator list.
\begin{enumerate}
  \item \emph{(Bounded-window targets in an unknown marking.)} For every $0\le d<n$, it is decidable from $(n,d)$ and $(h_1,\dots,h_p)$ whether $H$ passes in dimension $d$. When $H$ passes, the algorithm outputs a witnessing marking $f\in\Aut(F)$ and a uniform window bound $K\ge0$. If $H$ passes for some $d\le2$, this yields a decision algorithm for $\problem(U,H)$ for every input tuple $U$. In ranks $n\le2$ the tuple problem is decidable for all targets independently of this test.
  \item \emph{(Finite-index subgroups of basis-power subgroups.)} In every rank $n\ge0$, it is decidable from $(h_1,\dots,h_p)$ whether there exist a marking $\beta\in\Aut(F)$, a subset $J\subseteq X$, and positive integers $(m_x)_{x\in J}$ such that $\beta(H)$ is a finite-index subgroup of the power subgroup $\langle x^{m_x}:x\in J\rangle$. On every target $H$ in this class, $\problem(U,H)$ is decidable for every input tuple $U$.
\end{enumerate}
\end{theorem}

\begin{remark}[Scope and boundaries of Theorem~\ref{thm:sub}]\label{rem:refusal}
Ranks $n\in\{0,1\}$ are elementary by direct substitution, and rank $n=2$ is already covered both by Silva and Weil~\cite[Theorem~2.6]{silva-weil-orbits} and by Theorem~\ref{thm:bounded} with $J=X$ and $B=0$. For $n\ge3$, the two target classes (passing for some $d\le2$, and finite index in a basis-power subgroup) of Theorem~\ref{thm:sub} are mutually incomparable (Proposition~\ref{prop:hierarchy}(4)), and a subgroup outside both classes receives no verdict from these methods. In particular, failure of the window test in dimension $d\le2$ never certifies $\neg\problem(U,H)$: an unbounded family of windows can coexist with both positive and negative instances on the same target. On a positive instance enumerate automorphisms and test the full predicate. For Theorem~\ref{thm:bounded} test both the cost and the automaton on the separated output. For Theorem~\ref{thm:sub} test all entries at the basepoint of the folded graph of $H$. We make no polynomial time claim.
\end{remark}

\subsection{Shortest automorphic images of powers in a subgroup}\label{subsec:power-statements}

Let $F=F(X)$ have finite rank $n\ge1$, let $u\in F\setminus\{1\}$, and let $H\le F$ be a finitely generated based subgroup. For each integer $m\ge1$, define the minimum successful image length
\begin{equation}\label{eq:L-def}
  L_{u,H}(m)=\min\big\{\,|e(u^m)| : e\in\Aut(F),\ e(u^m)\in H\,\big\}\in\ZZ_{\ge1}\cup\{\infty\},
\end{equation}
with $\min\varnothing=\infty$. For $H=F$ the answer is $m$ times the ordinary minimum cyclic length in the orbit of $u$~\cite[\S\S1.2--1.3]{rvw-2007}. We use explicit words throughout. The complexity of compressed minimization is a separate question~\cite[Open Problem~1.4]{kapovich-2026}. A proper based target couples orbit length with return periods and stem distances. Let $\Gamma=\Gamma(H)$ be the whole pointed folded Stallings graph of $H$ over $X$~\cite{stallings-1983}, retaining any stem from the basepoint $o\in V(\Gamma)$. Put $N=|V(\Gamma)|\ge1$, let $d_\Gamma(v)$ denote the graph distance in $\Gamma$ from $o$ to $v\in V(\Gamma)$, and set $R_\Gamma=\max_{v\in V(\Gamma)} d_\Gamma(v)$.

Let $\mathcal{C}(u)$ be the set of all cyclically reduced words in $\mathcal{R}_X$ conjugate in $F$ to $e(u)$ for some $e\in\Aut(F)$; since $\Inn(F)\le\Aut(F)$, $\mathcal{C}(u)$ coincides with the set of cyclically reduced automorphic images of $u$ and is closed under cyclic rotations. Because $\Gamma$ is folded and carries inverse edges, reading any word $w\in\mathcal{C}(u)$ defines a partial injection $\tau_w\colon V(\Gamma)\rightharpoonup V(\Gamma)$. Whenever $(\tau_w)^k(v)=v$ for some $k\ge1$, let $t_v(w)\in\{1,\dots,N\}$ be the least positive integer $t$ with $(\tau_w)^t(v)=v$; then $(\tau_w)^m(v)=v$ holds if and only if $t_v(w)\mid m$ (compare the relative-order analysis of Delgado, Ventura, and Zakharov~\cite[Corollary~6.29]{dvz-2024}).

\begin{theorem}[Piecewise-affine profile of power lengths]\label{thm:profile}
For each $v\in V(\Gamma)$ and $1\le t\le N$, let
\[
  \ell_{u,H}(v,t)=\min\big\{\,|w| : w\in\mathcal{C}(u),\ t_v(w)=t\,\big\}\in\ZZ_{\ge1}\cup\{\infty\}.
\]
Then for every integer $m\ge1$,
\begin{equation}\label{eq:profile-formula}
  L_{u,H}(m)=\min_{\substack{v\in V(\Gamma),\ 1\le t\le N\\ t\mid m}}
  \big(m\,\ell_{u,H}(v,t)+2\,d_\Gamma(v)\big).
\end{equation}
Consequently, on every residue class of $m$ modulo $\lcm(1,\dots,N)$, either $L_{u,H}(m)=\infty$ identically or $L_{u,H}(m)$ agrees with a single affine function $a m+2 d$ ($a\in\ZZ_{\ge1}$, $0\le d\le R_\Gamma$) for all $m\ge\max(1,2R_\Gamma)$, with the minimizing pair $(a,2d)$ strictly unbeaten for $m>2R_\Gamma$. Moreover, given a single witness $e_0\in\Aut(F)$ with $e_0(u^s)\in H$ at some exponent $s\ge1$, one can effectively compute a finite table of pairs $(\ell,2d)$ and periods $t$ determining $L_{u,H}(m)$ for every multiple $m$ of $s$.
\end{theorem}

\begin{corollary}[Oracle equivalence with Problem~F39(a)]\label{cor:oracle}
Computing a finite description of the function $m\mapsto L_{u,H}(m)$ on all finite-rank inputs $(n,u,H)$ is equivalent under finite-query Turing reductions to deciding Bogopolski's Problem~F39(a) on all finite-rank inputs. When a single positive witness $e_0(u)\in H$ at exponent $s=1$ is supplied, the full function $L_{u,H}\colon\ZZ_{\ge1}\to\ZZ_{\ge1}$ is computable without an oracle.
\end{corollary}

In Section~\ref{sec:lengths} we apply Theorem~\ref{thm:profile} to the rank-five subgroup
\begin{equation}\label{eq:D3-def}
  D_3=\langle a^3,\,b^3,\,c^3,\,P^3,\,Q^3\rangle\le F(a,b,c),\qquad
  P=a^2 b^2 c^2 a,\quad Q=b^2 c^2 a^2 b,
\end{equation}
which defeats all $d\le2$ window tests in every marking and also lies outside the finite-index power-subgroup class of Theorem~\ref{thm:sub}(2). Consider the cyclically reduced words
\begin{equation}\label{eq:y-g-def}
  y=a(b^3 c^3)^2\inv{a}(b^2 a^3 c^2)^3\quad(|y|=35),\qquad
  g=(a^3 b^3\inv{a}^3 c^3)^2 P^3\quad(|g|=45),
\end{equation}
let $\sigma\in\Aut(F(a,b,c))$ be the cyclic permutation $\sigma(a)=b$, $\sigma(b)=c$, $\sigma(c)=a$, and write $\rot_i(w)$ for the cyclic rotation moving the first $i$ letters of $w$ to the end.

\begin{theorem}[Exact rank-three power gap and minimizing images]\label{thm:exact}
For $F=F(a,b,c)$, the subgroup $D_3$ of~\eqref{eq:D3-def}, and the input $y$ of~\eqref{eq:y-g-def} satisfying $|y^m|=35m$, one has
\begin{equation}\label{eq:45m}
  L_{y,D_3}(m)=45m\qquad\text{for every integer }m\ge1.
\end{equation}
Furthermore, for every $m\ge1$, the distinct automorphic images of $y^m$ in $D_3$ attaining the minimum length $45m$ are precisely the eighteen freely reduced words
\begin{equation}\label{eq:18-minimizers}
  \big(\rot_{3j}(h)\big)^m,\qquad h\in\{g,\sigma(g)\},\quad 0\le j\le 8.
\end{equation}
In particular, no additive constant $C(H)$ depending only on the target subgroup $H$ can satisfy $\min\{|e(w)|:e\in\Aut(F),\ e(w)\in H\}\le |w|+C(H)$ over all solvable inputs $w\in F$.
\end{theorem}

Theorem~\ref{thm:exact} sharpens the two-step hand-verifiable interval $36m\le L_{y,D_3}(m)\le 45m$ ($m\ge2$) proved first in Proposition~\ref{prop:gap}, establishing the exact constant multiplicative ratio $45/35=9/7$ for all $m\ge1$ on the family $\{y^m\}_{m\ge1}$. This example gives a necessary lower bound on a uniform multiplicative constant for $D_3$. We establish no general computable witness bound.

\subsection{Organization of the paper}\label{subsec:org}

Section~\ref{sec:methods} documents human and AI contributions, verification methods, and formalization boundaries. Section~\ref{sec:rows} treats pointed Stallings graphs, least supporting free factors, symmetric token cuts, and Puder completion to prove Theorem~\ref{thm:rows} and Corollary~\ref{cor:pack}, together with the parity counterexample (Example~\ref{ex:parity-loss}). Section~\ref{sec:fold} proves the relative fold criterion (Lemma~\ref{lem:fold}) and Theorem~\ref{thm:bounded}. Section~\ref{sec:window} develops simultaneous gap insertions, the $\{0,+\}$-summary weight-boundedness algorithm, and the common subgroup conjugator bound~\eqref{eq:bound}. Section~\ref{sec:marking} proves the simple-element carrying and transfer lemmas and completes Theorem~\ref{thm:sub}(1) via Feighn--Handel free factor systems. Section~\ref{sec:powers} establishes the rounded Whitehead descent with contravariant finite observations and coordinate-free overgroup recognition, completing Theorem~\ref{thm:sub}(2). Section~\ref{sec:lengths} constructs the all-rank hierarchy separating dimensions $0,1,2$, proves Theorem~\ref{thm:profile}, Corollary~\ref{cor:oracle}, Proposition~\ref{prop:gap}, and Theorem~\ref{thm:exact}, and prints the complete $46$-representative cyclic sublevel certificate (Tables~\ref{tab:sublevel} and~\ref{tab:reps}). Section~\ref{sec:checks} summarizes computational reproduction and the precise boundary of related Lean~4 developments.

\section{Methodology}\label{sec:methods}

This paper combines two private working texts of 1~January 2027. The following account is based on project records. AI tools contributed to the mathematical research, code, exposition and review.

\subsection{Human direction and AI tool roles}\label{subsec:roles}

Fereydoun Memarzanjany directed the project.

OpenAI \texttt{GPT-6.3 Astra} via Codex contributed the earlier research drafts, arguments and code on the row estimate, relative folding, window and coordinate tests, power descent, subgroup examples and return formula. Its contributions include the Python computations on the rank-three sublevel and earlier Lean developments, including the private companion \emph{Reduced free bases and primitivity blocking} under the same human direction.

Project records also credit Google \texttt{Gemini 4 Neon} with earlier Lean~4.34.1 infrastructure used in the special-case work, including Whitehead and rank-two methods. We do not attribute the general results here to a machine verification of those cases.

Google \texttt{Gemini 4 Carbon} drafted the combined exposition, expanded proofs, checked examples and literature, and prepared the certificate tables. OpenAI \texttt{GPT-6.3 Astra} via Codex (maximum reasoning effort) then independently examined that combined draft, checked sources and historical statements, repeated archived tests, and wrote a separate Python enumeration. It prepared this revision, including the qualifications on scope, the raw-word example, details of the carrying and descent arguments and the rotation convention. That examination concerned the preceding version.

\subsection{Verification scope and limits}\label{subsec:limits}

The general arguments are on paper. Proposition~\ref{prop:gap} and Theorem~\ref{thm:exact} also use finite exhaustive checks. Section~\ref{sec:lengths} gives the inputs, operations, certificate and counts. Section~\ref{sec:checks} specifies two ways to repeat the checks and separates additional tests from the proofs.

No complete Lean formalization accompanies this paper. Section~\ref{subsec:lean-scope} describes narrower precursors. Their sources, working drafts and test programs are private project materials. The finite mathematical certificate is printed here. We claim no public software or data deposit.

\section{Stallings graphs, least free factors, and uniform row estimates}\label{sec:rows}

We begin by recalling pointed Stallings graphs~\cite{stallings-1983}, using~\cite[\S3 and Theorems~5.1--5.2]{kapovich-myasnikov-2002} and~\cite[\S1.1]{silva-weil-ext}. Given a finite list $h_1,\dots,h_p\in\mathcal{R}_X$ generating $H\le F(X)$, form a pointed bouquet of directed loops for the nonempty generators at a basepoint $o$ subdivided to spell $h_1,\dots,h_p$, adjoin formal inverse edges $\inv{e}$ with label $\inv{\ell(e)}$ for every directed edge $e$, and iteratively identify any two edges sharing the same origin and label, finally trimming any degree-one vertices other than $o$. Because $h_1,\dots,h_p$ are freely reduced, their images in every quotient remain non-backtracking at all interior vertices, so no non-base leaves actually arise when $h_i\neq\varepsilon$ (and $\Gamma(H)=\{o\}$ when $H=\{1\}$). The resulting connected inverse graph $\Gamma(H)$ is deterministic (folded): each vertex has at most one outgoing edge of each label in $\Sigma_X$. Freely reduced words representing elements of $H$ are precisely the labels of reduced (non-backtracking) closed walks in $\Gamma(H)$ from $o$ to $o$. Since the generator walks $h_1,\dots,h_p$ cover $\Gamma(H)$, every vertex $v\in V(\Gamma(H))$ is reachable from $o$ by a reduced path of length at most
\begin{equation}\label{eq:sH-def}
  s_H=\sum_{i=1}^p |h_i|.
\end{equation}
Any path in $\Gamma(H)$ may equivalently be read in the right Schreier coset graph on $H\backslash F$, where $o$ corresponds to $H$ and right multiplication by $z\in\Sigma_X$ follows the unique $z$-edge when present in $\Gamma(H)$.

\subsection{The least supporting free factor}\label{subsec:least-factor}

Recall that a subgroup $K\le G$ of a free group $G$ is a \emph{free factor} of $G$, written $K\le_{\mathrm{ff}} G$, if $G=K*K'$ for some subgroup $K'\le G$. Choose a basis adapted to this splitting. For any $M\le G$, the component of the basepoint in the right Schreier graph $M\backslash G$ using only the basis of $K$ carries $M\cap K$. A spanning tree of this component extends to one of the full graph, so its fundamental loops are a subset of a basis of $M$. Hence $M\cap K\le_{\mathrm{ff}} M$. Transitivity gives a free factor of $G$ if $M$ is one. In finite rank, an arbitrary intersection of free factors equals a finite subintersection of minimum rank, since any further strict decrease would decrease rank.

We will also use Hopficity in finite rank. Any nonempty reduced word labels a path on distinct successive vertices. Its letters prescribe partial permutations there, since the path is reduced. Complete each to a permutation to get a finite group detecting the word. Precomposition by a surjective endomorphism acts injectively and hence bijectively on the finite set of homomorphisms to each such group. Thus no nonidentity element can lie in its kernel. For the least factor construction below compare the earlier work of Stong discussed in~\cite[\S\S1.3--1.4]{dicks-factor}.

\begin{lemma}[Computation and endomorphism invariance of the least supporting factor]\label{lem:least-factor}
Let $U=(u_1,\dots,u_s)$ be a tuple in $F=F(X)$ and set $L=\langle u_1,\dots,u_s\rangle\le F$.
\begin{enumerate}
  \item There is a unique least free factor $S\le_{\mathrm{ff}} F$ containing $L$. Moreover, one can effectively compute a subset $I\subseteq X$ (with $|I|=\rk(S)$) and an automorphism $\delta\in\Aut(F)$ such that $\delta(S)=F(I)$.
  \item For every injective endomorphism $h\colon F\to F$ satisfying $h(u_r)=u_r$ for all $1\le r\le s$, one has $h(S)=S$.
\end{enumerate}
\end{lemma}

\begin{proof}
Uniqueness of $S$ follows by intersecting all free factors of $F$ containing $L$. To compute $S$ and prove~(2), consider any finitely generated subgroup $K\le F$ containing $L$ with the property that no proper free factor of $K$ contains $L$ (an algebraic extension of $L$ as in~\cite[Definition~11.1 and Theorem~11.2]{kapovich-myasnikov-2002}, in the tradition of Takahasi~\cite{takahasi-1951}, and this includes $S$, since a proper free factor of $S$ would be a proper free factor of $F$). We claim that the natural pointed graph morphism $\iota\colon\Gamma(L)\to\Gamma(K)$ induced by $L\le K$ is surjective on vertices and edges. For $L=\{1\}$, no nonidentity free group lacks the proper free factor $\{1\}$, so $K=\{1\}$ and $\Gamma(L)=\Gamma(K)=\{o\}$. For $L\neq\{1\}$, let $\Delta=\iota(\Gamma(L))\subseteq\Gamma(K)$. Since $\Gamma(L)$ is connected and based at $o_L$ with $\iota(o_L)=o_K$, $\Delta$ is a connected subgraph of $\Gamma(K)$ containing $o_K$. Choose a spanning tree $T_\Delta$ of $\Delta$; since $T_\Delta$ is an acyclic subgraph of the connected graph $\Gamma(K)$, it extends to a spanning tree $T_K$ of $\Gamma(K)$ satisfying $T_K\cap E(\Delta)=E(T_\Delta)$. In the free basis of $K=\pi_1(\Gamma(K),o_K)$ indexed by positive edges outside $T_K$, those edges lying in $\Delta$ have fundamental loops wholly within $\Delta$ and form a subset of that basis generating $\pi_1(\Delta,o_K)$. Hence $\pi_1(\Delta,o_K)$ is a free factor of $K$ containing $\iota_*(\pi_1(\Gamma(L),o_L))=L$, forcing $\pi_1(\Delta,o_K)=K$. Because $\Gamma(K)$ is folded and has no non-base leaves, every edge of $\Gamma(K)$ lies on some reduced closed walk at $o_K$, and reduced closed walks in $\Gamma(K)$ are unique given their starting vertex and label, thus $\Delta=\Gamma(K)$ and $\iota$ is surjective.

Every surjective pointed morphism $\Gamma(L)\twoheadrightarrow\Gamma(K)$ into a folded graph is determined by the vertex partition it induces on the finite set $V(\Gamma(L))$. Consequently, there are only finitely many algebraic extensions $K\ge L$ in $F$, and a finite list containing them all is computable by partitioning $V(\Gamma(L))$ and folding. For each candidate $K$ of rank $r\le n$, extract a spanning-tree free basis $(v_1,\dots,v_r)$ of $K$. Because $\Aut(K)$ extends across $F=K*K'$ whenever $K\le_{\mathrm{ff}} F$, $K$ is a free factor of $F$ if and only if $(v_1,\dots,v_r)$ extends to a free basis of $F$, i.e., lies in the $\Aut(F)$-orbit of $(x_1,\dots,x_r)$. Decide this orbit equivalence by Whitehead's based tuple algorithm~\cite[\S1 and Theorem~3.3]{dicks-2017}, select the unique passing candidate $S$ of minimum rank $r$, set $I=\{x_1,\dots,x_r\}$ ($I=\varnothing$ and $\delta=\mathrm{id}_F$ if $r=0$), and recover $\delta\in\Aut(F)$ sending $(v_1,\dots,v_r)$ to $(x_1,\dots,x_r)$ by enumerating $\Aut(F)$. This proves~(1).

For clarity on the Whitehead input here and below, the length in~\cite[\S1, Theorem~3.3]{dicks-2017} is measured on a finite set of words or conjugacy classes. Local minima are global and joined at equal length by Whitehead changes and signed permutations. Acting inversely on the words translates basis changes to moves on words. The changes in the proof fix the multiplier (see the construction before (3.2)), and inverses are cuts again. More specifically, the local inequalities used in that proof are for these changes and their counterparts with the two bases exchanged. Apply the distance reduction of Theorem~3.3 with one basis locally minimal for cuts and the other globally minimal. The step changes the latter at equal length, keeping it globally minimal, so induction on the distance reaches the first up to signs and permutation. Thus one may descend strictly and search a finite minimum level, keeping the order of entries along every path. For ordered orbit tests first require the same equality pattern on both sides, then retain just the first copy of each entry. Identities may be checked and dropped. In this way no multiplicity version of the length theorem is required.

For~(2), let $h\colon F\to F$ be an injective endomorphism fixing $U$ pointwise, so $h|_L=\mathrm{id}_L$ and $L=h(L)\le h(S)$. As noted before the lemma, since $S\le_{\mathrm{ff}} F$, the intersection $h(S)\cap S$ is a free factor of $h(S)$, and it contains $L$. Because $h|_S\colon S\xrightarrow{\sim} h(S)$ is an isomorphism fixing $L$ pointwise and $S$ has no proper free factor containing $L$, transport of structure along $h|_S$ shows that $h(S)$ also has no proper free factor containing $L$. Therefore $h(S)\cap S=h(S)$, i.e., $h(S)\le S$. Iterating gives a descending chain $S\ge h(S)\ge h^2(S)\ge\cdots$ in which every term $h^k(S)\cong S$ contains $L$ and admits no proper free factor containing $L$. Since all such subgroups belong to the finite family of folded quotients of $\Gamma(L)$, there exists $k\ge0$ with $h^{k+1}(S)=h^k(S)$. Injectivity of $h^k$ yields $h(S)=S$.
\end{proof}

\subsection{Symmetric cut marks and seam corrections}\label{subsec:cuts}

Let $P\subseteq\mathcal{R}_X$ be a regular language of freely reduced words recognized by a deterministic finite automaton $\mathcal{A}=(Q,\Sigma_X,\tau,q_0,Q_{\mathrm{acc}})$ with $|Q|\le q$, satisfying $\varepsilon\in P$ and closed under contiguous factors and group-word inversion.

\begin{remark}[Reduced outputs and raw representatives]\label{rem:raw-counterexample}
If a $q$-state factorial, inverse-closed language $P$ containing $\varepsilon$ also accepts unreduced strings, but acceptance is still tested on $\red(e(u_r))$, intersect $P$ with $\mathcal R_X$. A product with at most $q(2n+2)$ states suffices, and the literal piece count on reduced words is unchanged. In contrast, allowing acceptance of \emph{some raw representative} of each image would invalidate the estimate. In $F(a,b)$ take $U=(b)$ and forbid consecutive letters from $\{a,\inv a\}$ in raw strings. This fixed three-state language satisfies the closure assumptions. The automorphism fixing $a$ and sending $b$ to $a^N b$ has accepted representative $(a b\inv b)^N b$, yet every automorphism preserving that image has a reduced $b$-row requiring at least $N$ pieces. Each piece meets the initial run in at most one letter.
\end{remark}

For any freely reduced word $w=w_1\cdots w_m\in\mathcal{R}_X$ ($m=|w|\ge0$), consider the $m+1$ cut positions $0,1,\dots,m$, where cut $i$ separates the prefix $w_1\cdots w_i$ from the suffix $w_{i+1}\cdots w_m$. Mark the endpoints $0$ and $m$. Mark an interior cut $i\in\{1,\dots,m-1\}$ with a \emph{forward mark} if some suffix $s$ of $w_1\cdots w_i$ satisfies $s\in P$ and $s w_{i+1}\notin P$. Also include the reflected forward marks from $\inv{w}=\inv{w}_m\cdots\inv{w}_1$: since $P=\inv{P}$, cut $j\in\{1,\dots,m-1\}$ in $w$ receives a reflected (\emph{reverse}) mark if and only if some prefix $p$ of $w_{j+1}\cdots w_m$ satisfies $p\in P$ and $w_j p\notin P$. Call the nonempty subwords $w_{a+1}\cdots w_b$ between consecutive marked positions $a<b$ the \emph{tokens} of $w$, writing $\mathcal{T}(w)$ for the ordered list of tokens ($\mathcal{T}(\varepsilon)=()$).

\begin{lemma}[Token properties and bounded seam replacement]\label{lem:seam}
For every $w\in\mathcal{R}_X$, every token in $\mathcal{T}(w)$ is a $P$-piece, $\mathcal{T}(\inv{w})$ is obtained from $\mathcal{T}(w)$ by reversing the list and inverting each token, and every $w\in P$ has $|\mathcal{T}(w)|\le1$. Furthermore, whenever $u,v\in\mathcal{R}_X$ have freely reduced concatenation $u v\in\mathcal{R}_X$, their token lists decompose as
\[
  \mathcal{T}(u)=D\,E,\qquad \mathcal{T}(v)=G\,H,\qquad \mathcal{T}(u v)=D\,T\,H,
\]
where the token lists $E G$ and $T$ have identical underlying string concatenation in $\mathcal{R}_X$, and their token counts satisfy
\[
  |E|+|G|+|T|\le 8q+4\le 4(2q+3).
\]
\end{lemma}

\begin{proof}
Let $w_{a+1}\cdots w_b$ ($0\le a<b\le |w|$) be a token of $w$. If $b-a=1$, it is a single letter in $\Sigma_X$, hence a $P$-piece. Suppose $b-a\ge2$ and $w_{a+1}\cdots w_b\notin P$, and let $k\in\{1,\dots,b-a\}$ be minimal with $w_{a+1}\cdots w_{a+k}\notin P$. If $k=1$, then $w_{a+1}\notin P$; taking the empty prefix $p=\varepsilon\in P$ of $w_{a+2}\cdots w_b$ gives $w_{a+1}p\notin P$, producing a reverse mark at $a+1\in(a,b)$, a contradiction. If $k\ge2$, then $s=w_{a+1}\cdots w_{a+k-1}\in P$ and $s w_{a+k}\notin P$, producing a forward mark at $a+k-1\in(a,b)$, again a contradiction. Thus $w_{a+1}\cdots w_b\in P$. Inversion symmetry of $\mathcal{T}$ is immediate from the symmetric definition of forward and reverse marks. If $w\in P$, factoriality puts every factor of $w$ in $P$, so no interior cut is marked and $|\mathcal{T}(w)|\le1$.

Next, let $w_{a+1}\cdots w_b\in P$ be any permitted contiguous interval of $w\in\mathcal{R}_X$. Suppose $i\in(a,b)$ carries a forward mark, witnessed by a suffix $s$ of $w_1\cdots w_i$ with $s\in P$ and $s w_{i+1}\notin P$. Because $w_{a+1}\cdots w_{i+1}$ is a factor of $w_{a+1}\cdots w_b\in P$ and $P$ is factorial, $s$ cannot begin at or after cut $a$; hence $s=s_0\,w_{a+1}\cdots w_i$ for a nonempty suffix $s_0$ of $w_1\cdots w_a$. Record the automaton state $\sigma=\tau^*(q_0,s_0)\in Q$ upon entering cut $a$. No second cut $i'\in(i,b)$ can have its forward mark witnessed by the same entry state $\sigma$: if $\tau^*(q_0,s'_0)=\sigma$, then
\[
  \tau^*(q_0,s'_0\,w_{a+1}\cdots w_{i'})=\tau^*(\sigma,w_{a+1}\cdots w_{i'})=\tau^*(q_0,(s w_{i+1})\,w_{i+2}\cdots w_{i'}),
\]
which cannot lie in $Q_{\mathrm{acc}}$ because $s w_{i+1}\notin P$ and $P$ is factorial, so no extension of $s w_{i+1}$ belongs to $P$. Therefore $(a,b)$ contains at most $|Q|\le q$ forward marks. Since $\inv{w}_b\cdots\inv{w}_{a+1}\in P$, applying the same $q$-state automaton $\mathcal{A}$ left-to-right to $\inv{w}$ shows that $(a,b)$ also contains at most $q$ reverse marks, and hence at most $2q$ interior marks in total.

Now let $u=u_1\cdots u_{m_1}$ and $v=v_1\cdots v_{m_2}$ satisfy $u v\in\mathcal{R}_X$. If $u=\varepsilon$ or $v=\varepsilon$, taking $E=G=T=()$ gives $|E|+|G|+|T|=0$. Assume $m_1,m_2\ge1$. Since $\varepsilon\in P$, let $s_u=u_{a+1}\cdots u_{m_1}\in P$ ($0\le a\le m_1$) be the longest suffix of $u$ belonging to $P$, and let $p_v=v_1\cdots v_b\in P$ ($0\le b\le m_2$) be the longest prefix of $v$ belonging to $P$.

We check first that cut $a$ is marked in both $u$ and $u v$. If $a=0$, cut $0$ is the left endpoint of both. If $0<a<m_1$, maximality of $s_u$ gives $s_u\in P$ and $u_a s_u\notin P$; since $s_u$ is a prefix of $u_{a+1}\cdots u_{m_1}$ and of $u_{a+1}\cdots u_{m_1}v$, cut $a$ carries a reverse mark in both $u$ and $u v$. If $a=m_1$, then $s_u=\varepsilon$ and $u_{m_1}\notin P$, so $m_1$ is the right endpoint of $u$ and carries a reverse mark (via $p=\varepsilon\in P$) in $u v$. Next, for every cut $i\in[0,a)$, forward marks depend only on $u_1\cdots u_{i+1}$ and thus agree in $u$ and $u v$; every reverse mark in $u$ persists in $u v$, and no new reverse mark at $i<a$ can appear in $u v$ because a witnessing prefix $p\in P$ crossing cut $m_1$ would contain $u_{i+1}\cdots u_{m_1}$ as a factor, placing $u_{i+1}\cdots u_{m_1}\in P$ of length $m_1-i>m_1-a$ and contradicting maximality of $s_u$. Hence $u$ and $u v$ have identical marks on $[0,a]$, defining a common prefix token list $D$. By inversion symmetry applied to $\inv{v}\,\inv{u}$, cut $b$ in $v$ and cut $m_1+b$ in $u v$ are marked, and all marks on $[b,m_2]$ in $v$ match those on $[m_1+b,m_1+m_2]$ in $u v$, defining a common suffix token list $H$.

Let $E$ be the tokens of $u$ on $[a,m_1]$ (spelling $s_u\in P$), $G$ the tokens of $v$ on $[0,b]$ (spelling $p_v\in P$), and $T$ the tokens of $u v$ on $[a,m_1+b]$ (spelling $s_u p_v$). Because $s_u\in P$ and $p_v\in P$ are permitted intervals, $(a,m_1)$ has at most $2q$ marks in $u$ and in $u v$, $(0,b)$ has at most $2q$ marks in $v$, and $(m_1,m_1+b)$ has at most $2q$ marks in $u v$, with at most one additional mark at the join $m_1$. Thus $|E|\le 2q+1$, $|G|\le 2q+1$, and $|T|\le 4q+2$, whence $|E|+|G|+|T|\le 8q+4\le 4(2q+3)$.
\end{proof}

\subsection{Diagram equations and Puder completion}\label{subsec:completion}

We now construct the bounded equation systems and the partial-basis completion needed for Theorem~\ref{thm:rows}.

\begin{lemma}[Completion of a partial basis with bounded piece growth]\label{lem:complete}
Let $P\subseteq\mathcal{R}_X$ satisfy $\varepsilon\in P$, $P=\inv{P}$, and factoriality, and let $M\ge1$. Every ordered partial basis $(w_1,\dots,w_r)$ of $F=F(X)$ ($0\le r\le n$) with $\nu_P(\red(w_i))\le M$ for all $1\le i\le r$ extends to an ordered free basis $(w_1,\dots,w_n)$ of $F$ satisfying
\[
  \nu_P(\red(w_j))\le (4n+4)M\qquad\text{for all }1\le j\le n.
\]
\end{lemma}

\begin{proof}
If $r=0$, the original basis $(x_1,\dots,x_n)$ satisfies $\nu_P(x_j)\le 1\le (4n+4)M$. Assume $r\ge1$ (so $n\ge1$), assume each $w_i$ is freely reduced, put $K=\langle w_1,\dots,w_r\rangle\le_{\mathrm{ff}} F(X)$, and let $Z\subseteq X$ be the set of unsigned generators occurring in $w_1,\dots,w_r$. By the intersection property of Section~\ref{subsec:least-factor}, we have $K=F(Z)\cap K\le_{\mathrm{ff}} F(Z)$, so $1\le r=\rk(K)\le |Z|\le n$. Because every $w_i\in K$ is freely reduced, $w_i$ reads a reduced closed walk at $o$ in the pointed Stallings graph $\Gamma_0=\Gamma_Z(K)$, so every letter of $Z$ appears on at least one edge of $\Gamma_0$, and the pointed projection $\Gamma_0\to R_Z$ onto the one-vertex rose on $Z$ is surjective on vertices and edges.

By Puder's quotient-distance theorem for pointed core graphs~\cite[Theorem~1.1 and Remark~3.8]{puder-2014}, $K\le_{\mathrm{ff}} F(Z)$ implies that the shortest chain of immediate surjective quotients
\[
  \Gamma_0\twoheadrightarrow\Gamma_1\twoheadrightarrow\cdots\twoheadrightarrow\Gamma_m=R_Z
\]
has length $m=|Z|-r$. Each immediate surjective quotient $\Gamma_t\twoheadrightarrow\Gamma_{t+1}$ is obtained by identifying a single pair of distinct vertices $p_t,q_t\in V(\Gamma_t)$ and folding, which increases $\rk(\pi_1(\Gamma_t,o))$ by at most $1$ and hence here by $1$ at every step. If $u_t,v_t\in\mathcal{R}_Z$ label simple (vertex-injective) paths in $\Gamma_t$ from $o$ to $p_t$ and $q_t$, then identifying $p_t$ with $q_t$ and folding yields $\pi_1(\Gamma_{t+1},o)=\langle\pi_1(\Gamma_t,o),\,\red(u_t\inv{v}_t)\rangle$. Setting $w_{r+t+1}=\red(u_t\inv{v}_t)$ ($0\le t<m$), we obtain $|Z|$ elements $(w_1,\dots,w_{|Z|})$ generating $\pi_1(R_Z,o)=F(Z)$, which by Hopficity of finite-rank free groups form a free basis of $F(Z)$. Appending the $|X\setminus Z|=n-|Z|$ unused generators $X\setminus Z$ (each having $\nu_P\le1$) yields a free basis of $F(X)$.

It remains to bound $\nu_P(\red(u_t\inv{v}_t))$ in $\Gamma_t$. Since $w_1,\dots,w_r\in\mathcal{R}_Z$ never backtrack at consecutive letters and the bouquet of $w_1,\dots,w_r$ maps surjectively onto $\Gamma_t$, every edge of $\Gamma_t$ is traversed by at least one original row $w_i$, and every vertex $v\neq o$ of $\Gamma_t$ has degree at least $2$. Mark $o$ together with all vertices of $\Gamma_t$ of degree at least $3$, writing $M_t\subseteq V(\Gamma_t)$ for the marked set. Since $\beta_1(\Gamma_t)=r+t\le n$ and at most one vertex ($o$) can have degree $1$, the Euler-characteristic degree sum $2\beta_1(\Gamma_t)-2=\sum_{v\in V(\Gamma_t)}(\deg(v)-2)$ bounds the count of degree-$\ge3$ vertices by $2\beta_1(\Gamma_t)-2+|\{v:\deg(v)=1\}|$, giving $|M_t|\le 2\beta_1(\Gamma_t)\le 2n\le 2n+1$.

A simple path $u_t$ from $o\in M_t$ to $p_t$ visits each marked vertex at most once, so $u_t$ decomposes as a literal concatenation of at most $|M_t|\le 2n+2$ segments, each of which is either a maximal chain between marked vertices whose interior vertices are all unmarked (hence bivalent and distinct from $o$, including closed loops at one marked vertex) or a prefix of one such chain ending at $p_t$. Take any edge $e$ of such a chain $C$, and pick an original row $w_i$ (or $\inv{w}_i$) traversing $e$ forward. Because $w_i$ starts and ends at $o\in M_t$ and never backtracks, $w_i$ can neither terminate nor turn at any unmarked bivalent interior vertex of $C$, and must therefore traverse the entire chain $C$ contiguously. Thus every segment of $u_t$ is a contiguous factor of some $w_i$ or $\inv{w}_i$, whence factor monotonicity of $\nu_P$ gives $\nu_P(u_t)\le(2n+2)M$. The same bound holds for $v_t$, and subadditivity of $\nu_P$ under free reduction yields $\nu_P(\red(u_t\inv{v}_t))\le\nu_P(u_t)+\nu_P(v_t)\le(4n+4)M$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rows}]
Compute $I\subseteq X$ and $\delta\in\Aut(F)$ with $\delta(S)=F(I)$ for the least free factor $S\le_{\mathrm{ff}} F$ containing $\langle U\rangle$ by Lemma~\ref{lem:least-factor}(1). Put $\widetilde{U}=\delta(U)=(\tilde{u}_1,\dots,\tilde{u}_s)$ and $l_0=|\widetilde{U}|=\sum_{r=1}^s |\tilde{u}_r|$; every $\tilde{u}_r$ uses only letters of $\Sigma_I$.

Given any $e\in\Aut(F)$ with $\red(e(u_r))\in P$ ($1\le r\le s$), set $b=e\circ\delta^{-1}\in\Aut(F)$, so $b(\widetilde{U})=e(U)$ lies entrywise in $P$. Form a multiplication diagram of freely reduced words in $\mathcal{R}_X$ containing $\varepsilon$ (for $1$), the $2n$ signed generator images $\red(b(x))$ and $\red(b(\inv{x}))$ ($x\in X$), and for each $\tilde{u}_r=z_{r,1}\cdots z_{r,m_r}$ ($m_r=|\tilde{u}_r|$) the successive partial products $p_{r,0}=\varepsilon$ and $p_{r,k}=\red(p_{r,k-1}\,b(z_{r,k}))$ ($1\le k\le m_r$, so $p_{r,m_r}=\red(b(\tilde{u}_r))\in P$), together with all their inverses. For each of the $l_0$ group multiplications $u\cdot v=w$ ($p_{r,k-1}\cdot b(z_{r,k})=p_{r,k}$), write the maximal boundary cancellation via three strings $l,t,r'\in\mathcal{R}_X$ (and their inverses) satisfying the three literal (cancellation-free) joins
\[
  u=l t,\qquad v=\inv{t}\,r',\qquad w=l r'.
\]
In total this diagram uses at most $N_{\mathrm{var}}=2(1+n+4l_0+s)$ reduced-word entries (fixing outputs $o_r=p_{r,m_r}\in P$) and $3l_0$ literal joins.

Let $\mathcal{N}\subseteq P\setminus(\{\varepsilon\}\cup\Sigma_X)$ be the inverse closure of the set of multi-letter tokens appearing either in the three varying lists $E,G,T$ of Lemma~\ref{lem:seam} at any of the $3l_0$ literal joins, or as the unique token (when nonempty) of any output entry $o_r\in P$ ($1\le r\le s$). Because no nonempty freely reduced word equals its own inverse, inversion partitions $\mathcal{N}$ into pairs $\{\tau,\inv{\tau}\}$. Form an auxiliary free basis $\widetilde{X}=X\sqcup Z_{\mathcal{N}}$ by adjoining one fresh generator $z_{\{\tau,\inv{\tau}\}}$ per pair, so that
\[
  |\widetilde{X}|\le n + 3l_0\cdot 4(2q+3) + s = n + 12l_0(2q+3) + s.
\]
Designate one representative of each pair as positive and encode the opposite orientation by the inverse letter. In expressions such as $C(E)$ encode the displayed token list directly, without recomputing cuts on its concatenation. For any $w\in\mathcal{R}_X$ with token list $\mathcal{T}(w)=(\tau_1,\dots,\tau_k)$, define its encoding $C(w)\in F(\widetilde{X})$ by mapping each $\tau_j\in\mathcal{N}$ to $z_{\{\tau_j,\inv{\tau}_j\}}^{\pm1}$ and each $\tau_j\notin\mathcal{N}$ literally to $\tau_j\in F(X)\le F(\widetilde{X})$. Then $C(\inv{w})=C(w)^{-1}$, the decoding homomorphism $\pi\colon F(\widetilde{X})\to F(X)$ sending $z_{\{\tau,\inv\tau\}}\mapsto\tau$ for the positive representative $\tau$ and fixing $X$ satisfies $\pi(C(w))=w$, every output encoding $C(o_r)$ has reduced length at most $1$ in $F(\widetilde{X})$, and at each literal join $u v=w$ with $\mathcal{T}(u)=D E$, $\mathcal{T}(v)=G H$, $\mathcal{T}(u v)=D T H$ we have in $F(\widetilde{X})$
\begin{equation}\label{eq:seam-correction}
  C(w)=C(u)\,\kappa\,C(v),\qquad \kappa=C(E)^{-1}C(T)C(G)^{-1},
\end{equation}
where $\pi(\kappa)=\red(E)^{-1}\red(T)\red(G)^{-1}=1$ in $F(X)$ and $|\kappa|_{\widetilde{X}}\le |E|+|T|+|G|\le 4(2q+3)$ because every token in $E,G,T$ lies in $\mathcal{N}\cup\Sigma_X$ and encodes to length $1$.

Introduce one variable $Y_\alpha\in F(\widetilde{X})$ per diagram entry $\alpha$. Impose the $3l_0$ seam-corrected join equations $Y_w=Y_u\,\kappa\,Y_v$, the inverse and identity equations $Y_{\inv{\alpha}}=Y_\alpha^{-1}$ and $Y_1=1$, the fixed output equations $Y_{o_r}=C(o_r)$ (of length $\le1$), and the rational constraint requiring each $Y_\alpha$ to have the same mod-two exponent vector in $(\ZZ/2\ZZ)^{\widetilde{X}}$ as $C(\alpha)$. The assignment $Y_\alpha=C(\alpha)$ solves this system.

Crucially, computing an upper bound $M$ on a short solution requires neither $b$ nor the decoding map $\pi$: enumerate all abstract systems of at most $N_{\mathrm{var}}$ variables and $3l_0$ joins over numbered alphabets of size at most $n+12l_0(2q+3)+s$, all constant words $\kappa$ of length at most $4(2q+3)$, all output constants of length at most $1$, and all mod-two parity vectors. Evaluate rank-zero systems directly. In the other cases test solvability in $F(\widetilde{X})$ with rational constraints by Diekert, Guti{\'e}rrez, and Hagenah~\cite[Theorem~2]{dgh-2005}; on each solvable system, enumerate reduced variable assignments in $F(\widetilde{X})$ by increasing maximum word length until a solution is found, and let $M\ge1$ be the maximum length over these finitely many solvable templates.

Now take a solution $(Y_\alpha)$ of length at most $M$ in $F(\widetilde{X})$ for the actual system determined by $b$, and define a homomorphism $a\colon F(X)\to F(X)$ on generators by $a(x)=\pi(Y_{b(x)})$ ($x\in X$). Since $\pi(\kappa)=1$ at every join, evaluating the multiplication triangles under $\pi$ gives $a(\tilde{u}_r)=\pi(Y_{o_r})=\pi(C(o_r))=o_r=b(\tilde{u}_r)$ for all $1\le r\le s$. Because every letter of $\Sigma_{\widetilde{X}}$ decodes under $\pi$ to a single $P$-piece ($\Sigma_X\cup\mathcal{N}$) and $\nu_P$ is subadditive, $\nu_P(\red(a(x)))\le |Y_{b(x)}|_{\widetilde{X}}\le M$ for all $x\in X$. Moreover, the mod-two abelianization $\ab_2\colon F(X)\to(\ZZ/2\ZZ)^X$ factors on $F(\widetilde{X})$ as $\ab_2\circ\pi=\bar{\pi}_2\circ\widetilde{\ab}_2$; thus $\widetilde{\ab}_2(Y_{b(x)})=\widetilde{\ab}_2(C(b(x)))$ implies $\ab_2(a(x))=\ab_2(b(x))$ for every $x\in X$. Because $b\in\Aut(F)$, the mod-two exponent matrix of $a$ equals that of $b$ and lies in $\mathrm{GL}_n(\FF_2)$. Hence the $n$-generated free subgroup $a(F)\le F$ has rank at most $n$ while mapping onto $(\ZZ/2\ZZ)^n$, forcing $\rk(a(F))=n$; by Hopficity of $F_n$, $a\colon F\twoheadrightarrow a(F)\cong F_n$ is an isomorphism onto its image, so $a$ is injective.

Apply Lemma~\ref{lem:least-factor}(2) to the injective endomorphism $h=b^{-1}\circ a\colon F\to F$ and the tuple $\widetilde{U}$, whose least supporting free factor in $F$ is $\delta(S)=F(I)$. Since $h$ fixes $\widetilde{U}$ pointwise, $b^{-1}(a(F(I)))=F(I)$, so $a(F(I))=b(F(I))\le_{\mathrm{ff}} F$. Because $a$ is injective, $(a(x))_{x\in I}$ is a free basis of $b(F(I))$, hence an ordered partial basis of $F$ with at most $M$ pieces per row. By Lemma~\ref{lem:complete}, extend $(a(x))_{x\in I}$ to a full basis inducing $d\in\Aut(F)$ with $d|_{F(I)}=a|_{F(I)}$ and $\nu_P(\red(d(x)))\le (4n+4)M$ for all $x\in X$. Finally, put $f=d\circ\delta\in\Aut(F)$. Since $\tilde{u}_r=\delta(u_r)\in F(I)$, we have $f(u_r)=d(\tilde{u}_r)=a(\tilde{u}_r)=b(\tilde{u}_r)=e(u_r)$ for every $1\le r\le s$, and by subadditivity of $\nu_P$,
\[
  \nu_P(\red(f(x)))\le (4n+4)M\,\max\big(\{1\}\cup\{|\delta(x)|:x\in X\}\big)=:R
\]
for every $x\in X$.
\end{proof}

\begin{corollary}[Subgroup-packet and off-subset row bounds]\label{cor:pack}
Let $U=(u_1,\dots,u_s)$ be a tuple in $F=F(X)$.
\begin{enumerate}
  \item For any $H=\langle h_1,\dots,h_p\rangle\le F$ with $s_H=\sum_{i=1}^p |h_i|$, there is a computable $R_1\ge1$ such that whenever $e\in\Aut(F)$ satisfies $e(u_r)\in H$ ($1\le r\le s$), there exists $f\in\Aut(F)$ with $f(U)=e(U)$ for which each basis image $f(x)$ ($x\in X$) is a product of at most $R_1$ factors $p_{x,j} h_{x,j} q_{x,j}$ with $h_{x,j}\in H$ and $|p_{x,j}|,|q_{x,j}|\le 1+s_H$.
  \item For any $J\subseteq X$ and $B\ge0$, there is a computable $R_2\ge1$ such that whenever $e\in\Aut(F)$ satisfies $\cost_J(e(U))\le B$, there exists $f\in\Aut(F)$ with $f(U)=e(U)$ and $\cost_J(f(x))\le R_2\max(1,B)$ for all $x\in X$.
\end{enumerate}
\end{corollary}

\begin{proof}
For~(1), let $P_H\subseteq\mathcal{R}_X$ be the set of all contiguous factors of freely reduced words in $H$. To recognize $P_H$, take the automaton for reduced based loops, retain only states reachable from the start and able to reach a final state, make every remaining state initial and final, and determinize. Every accepted path extends on both sides to a successful run of the original automaton, and conversely every factor occurs on such a run. The language contains $\varepsilon$, and is factorial and inverse-closed. Apply Theorem~\ref{thm:rows} to get $R_1$. If $v\in P_H$ reads a walk from $v_1$ to $v_2$ in $\Gamma(H)$, choose reduced paths $\gamma_1,\gamma_2$ from $o$ to $v_1,v_2$ of length at most $s_H$; then $v=\inv{\gamma}_1(\gamma_1 v\inv{\gamma}_2)\gamma_2$ with $\gamma_1 v\inv{\gamma}_2\in H$, while a single letter $z\in\Sigma_X$ uses $z\cdot 1\cdot\varepsilon$ ($|z|=1\le 1+s_H$).

For~(2), let $P_{J,B}=\{w\in\mathcal{R}_X:\cost_J(w)\le B\}$, recognized by the product of the $(2n+2)$-state reduced-word DFA (start, last letter, rejecting sink) with a $(B+2)$-state saturating counter on $\Sigma_Y$. Apply Theorem~\ref{thm:rows} with $q=(2n+2)(B+2)$ to obtain $R_2$. Every $P_{J,B}$-piece in the literal decomposition of $\red(f(x))$ contributes at most $\max(1,B)$ letters of $\Sigma_Y$, giving $\cost_J(f(x))\le R_2\max(1,B)$.
\end{proof}

Corollary~\ref{cor:pack}(1) bounds the \emph{number} of subgroup packets $p_{x,j}h_{x,j}q_{x,j}$ per row without bounding the lengths of the unknown subgroup factors $h_{x,j}\in H$, and thus does not by itself decide unrestricted $\problem(U,H)$. Furthermore, freezing the exact image tuple $f(U)=e(U)$ in Theorem~\ref{thm:rows} is essential: preserving only subgroup acceptance and mod-two row parities can destroy the automorphic orbit altogether.

\begin{example}[Acceptance and mod-two parity without image freezing lose the orbit]\label{ex:parity-loss}
In $F(a,b,c)$, take $w=a^2 b^4 c^3$ and $H=\langle b a\inv{b},\,b c,\,b^3\rangle$. Note that $b a^i c=(b a\inv{b})^i(b c)\in H$ for every $i\in\ZZ$. For each integer $m\ge0$, the triple $e_m=(b a^{m+3}c,\,b a^{m+4}c,\,b)$ is a free basis of $F(a,b,c)$: indeed $(b a^{m+4}c)(b a^{m+3}c)^{-1}=b a\inv{b}$, from which conjugation by $b=e_m(c)$ recovers $a$, and then $c$ follows. Now edit only the second row by deleting four copies of $a$, defining the endomorphism $\tilde{e}_m=(b a^{m+3}c,\,b a^m c,\,b)$. Every row of $\tilde{e}_m$ has the exact same mod-two exponent vector as $e_m$, and both $e_m(w)$ and $\tilde{e}_m(w)$ are literal cancellation-free concatenations lying in $H$. Yet $\ab(\tilde{e}_m(w))=(6m+6,9,6)\in 3\ZZ^3$, whereas $\ab(w)=(2,4,3)\notin 3\ZZ^3$; since every automorphism preserves greatest common divisors of exponent vectors, $\tilde{e}_m(w)$ does not lie in the $\Aut(F(a,b,c))$-orbit of $w$.
\end{example}

\section{Relative folding and the bounded off-subset decision}\label{sec:fold}

Fix $X=J\sqcup Y$ with $d=|J|\le2$, $m=|Y|=n-d$, and $A=F(J)$, so $F=A*F(Y)$. By Corollary~\ref{cor:pack}(2), if there exists $e\in\Aut(F)$ satisfying the conditions of Theorem~\ref{thm:bounded}, there exists $f\in\Aut(F)$ with the exact same outputs $f(U)=e(U)$ and $\cost_J(f(x))\le R_2\max(1,B)$ for all $x\in X$. We may therefore branch over the finitely many choices of row patterns
\[
  \begin{aligned}
    R_x &= a_{x,0}\,y_{x,1}\,a_{x,1}\,y_{x,2}\cdots y_{x,b_x}\,a_{x,b_x} \\
    &\qquad (x\in X,\ 0\le b_x\le R_2\max(1,B),\ y_{x,k}\in\Sigma_Y)
  \end{aligned}
\]
and output patterns
\[
  \begin{aligned}
    W_r &= c_{r,0}\,z_{r,1}\,c_{r,1}\cdots z_{r,d_r}\,c_{r,d_r} \\
    &\qquad \Big(1\le r\le s,\ \sum_{r=1}^s d_r\le B,\ z_{r,k}\in\Sigma_Y\Big),
  \end{aligned}
\]
treating $a_{x,k},c_{r,k}$ as unknown variables in $A=F(J)$ (allowing the empty value $1\in A$).

Because $J\cap Y=\varnothing$ and each $y_{x,k}$ or $z_{r,k}$ has length $1$, a literal string $a_0 y_1 a_1\cdots y_b a_b$ with $a_k\in\mathcal{R}_J$ is freely reduced over $\Sigma_X$ if and only if $a_k\neq\varepsilon$ whenever $1\le k<b$ and $y_{k+1}=\inv{y}_k$. Impose $a_{x,k},c_{r,k}\in\mathcal{R}_J$ together with these nonemptiness guards; all of them are rational constraints on individual $A$-variables. Likewise, branch over the intermediate states of the input DFA $\mathcal{M}$ at every block boundary and separator $\#$ along $\sigma_\#(W_1,\dots,W_s)$ leading to an accepting state, and constrain each $c_{r,k}\in\mathcal{R}_J$ to induce its guessed state transition in $\mathcal{M}$ (again a rational constraint on $c_{r,k}$).

To enforce the group equations $f(u_r)=W_r$ ($1\le r\le s$) in $A*F(Y)$, substitute the row patterns $R_x$ and formal inverses $\inv{R}_x$ into $u_r$ followed by $\inv{W}_r$, collecting adjacent $A$-expressions into alternating products $B_0\eta_1 B_1\cdots\eta_{L_r}B_{L_r}$ ($\eta_j\in\Sigma_Y$, each $B_j$ a word in the $A$-variables and their inverses). Over $\Sigma_J\sqcup\Sigma_Y$, free reduction reduces such a product to $1\in F$ if and only if $L_r$ is even and there exists a noncrossing complete pairing of $\{1,\dots,L_r\}$ into pairs $(i<j)$ with $\eta_j=\inv{\eta}_i$ such that iteratively erasing innermost matched pairs requires the intervening $A$-product to equal $1\in A$, with the remaining outer $A$-product also equal to $1\in A$. Branching over the finitely many noncrossing opposite-sign pairings expresses $f(U)=(W_1,\dots,W_s)$ by equations in $A$. It remains to express generation $\langle R_{x_1},\dots,R_{x_n}\rangle=F$.

\begin{lemma}[Relative fold test]\label{lem:fold}
Let $d=|J|\le2$ and $A=F(J)$. For any fixed $n$-tuple of row patterns $(R_{x_1},\dots,R_{x_n})$ as above, the condition $\langle R_{x_1},\dots,R_{x_n}\rangle=F$ on values of the block variables in $A$ is equivalent to a computable finite disjunction of existential equation systems over $A$.
\end{lemma}

\begin{proof}
If $n=0$, then $F=\{1\}$ and generation holds identically. Assume $n\ge1$. By the universal property of $F=A*F(Y)$, left actions of $F$ on a set $\Omega$ correspond bijectively to pairs consisting of a left action of $A$ on $\Omega$ and a family of permutations $\{T_y\in\operatorname{Sym}(\Omega)\}_{y\in Y}$. Evaluated elements $r_1,\dots,r_n\in F$ generate $F$ if and only if in every such action $(\Omega,A,\{T_y\})$, every point $P_0\in\Omega$ fixed by $r_1,\dots,r_n$ is fixed by all of $A$ and by every $T_y$ ($y\in Y$): necessity is immediate, and sufficiency follows from the left-coset space $\Omega=F/H_0$ with $P_0=1\cdot H_0$ for $H_0=\langle r_1,\dots,r_n\rangle$.

Decompose each pattern $R_{x_k}$ into its alternating list of formal $A$-block symbols (retain symbols even when they evaluate to $1$) and single signed $\Sigma_Y$-letters (using a single empty $A$-token $1$ if $R_{x_k}$ is trivial), and unfold $R_{x_k}\cdot P_0=P_0$ from right to left starting at $P_0$, introducing a fresh point variable $P_i$ at each intermediate step and returning to $P_0$ on the leftmost token. Each step becomes one of three elementary conditions, with $s,t,l$ words in the $A$-block variables:
\[
  \begin{aligned}
    l P_i &= P_i\quad\text{(loop)},\qquad
    s P_i = t P_j\quad\text{(link, }i\neq j\text{)},\\
    T_y(s P_i) &= t P_j\quad\text{(directed }y\text{-edge, }y\in Y\text{)},
  \end{aligned}
\]
where a negative letter $\inv{y}$ from $P_i$ to $P_j$ is written as $T_y(1\cdot P_j)=1\cdot P_i$. If row $k$ has $L_k\ge1$ tokens, it introduces $L_k-1$ fresh vertices and $L_k$ conditions, so across all $n$ rows there are $v=1+\sum_{k=1}^n(L_k-1)\ge1$ vertex variables and $\#\text{loops}+\#\text{links}+\#\text{edges}=\sum_{k=1}^n L_k=v+n-1$ conditions. Because the intermediate points $P_i$ are uniquely determined by $P_0$ whenever $(P_0,\dots,P_{v-1})$ solves the system, $\langle r_1,\dots,r_n\rangle=F$ holds if and only if in every action and every solution $(P_0,\dots,P_{v-1})$, all $P_i$ coincide and are fixed by $A$ and $\{T_y\}_{y\in Y}$.

We transform the system by two equivalence-preserving reductions that keep $\#\text{loops}+\#\text{links}+\#\text{edges}=v_{\mathrm{cur}}+n-1$ (counting loops with list multiplicity):
\begin{enumerate}
  \item \emph{Link elimination.} A self-link $s P_i=t P_i$ becomes a loop $(t^{-1}s)P_i=P_i$ appended to vertex $i$'s loop list. A link $s P_i=t P_j$ between distinct vertices $i\neq j$ substitutes $P_j=(t^{-1}s)P_i$ throughout all remaining edges, links, and loops (conjugating each loop $l$ at $j$ to $(s^{-1}t)\,l\,(t^{-1}s)$ at $i$) and deletes vertex $j$ and the link.
  \item \emph{Same-color relative fold.} When no links remain, write $L_i\le A$ for the subgroup generated by the current loop list at vertex $i$. If two distinct directed edges of the \emph{same color} $y\in Y$ either start at the same vertex $i$, say $T_y(s P_i)=u_1 P_{j_1}$ and $T_y(t P_i)=u_2 P_{j_2}$, or end at the same vertex $i$, say $T_y(u_1 P_{j_1})=s P_i$ and $T_y(u_2 P_{j_2})=t P_i$, and satisfy $t^{-1}s\in L_i$, then $s P_i=t(t^{-1}s)P_i=t P_i$ in every solution; because $T_y$ is a bijection, we may delete the second edge and insert the link $u_1 P_{j_1}=u_2 P_{j_2}$.
\end{enumerate}

First fix actual block values in $A$ and run link eliminations and genuine $L_i$-membership folds to exhaustion. Let $V_{\mathrm{rem}}$ be the set of surviving vertices ($|V_{\mathrm{rem}}|=v_{\mathrm{term}}\ge1$), and form the disjoint union of left-coset spaces $\Omega_0=\bigsqcup_{i\in V_{\mathrm{rem}}}(A/L_i)$ with distinguished points $P_i=1\cdot L_i\in A/L_i$. Every loop in $L_i$ fixes $P_i$, and two translates $s P_i,t P_j\in\Omega_0$ coincide if and only if $i=j$ and $t^{-1}s\in L_i$. Because no same-color start-folds or end-folds remain, for each color $y\in Y$ the surviving $y$-edges specify a finite partial bijection $\tau_y$ between equal-sized finite subsets $D_y,I_y\subseteq\Omega_0$; since $|D_y\setminus I_y|=|I_y\setminus D_y|$, closing each maximal finite $\tau_y$-chain from $I_y\setminus D_y$ back to $D_y\setminus I_y$ and fixing $\Omega_0\setminus(D_y\cup I_y)$ pointwise extends $\tau_y$ to a permutation $T_y\in\operatorname{Sym}(\Omega_0)$. Thus if $\langle r_1,\dots,r_n\rangle=F$, all points $P_i$ ($i\in V_{\mathrm{rem}}$) must coincide in $\Omega_0$ and be fixed by $A$, forcing $v_{\mathrm{term}}=1$ and $L_{i_*}=A$ at the unique surviving vertex $i_*$. Moreover, every color $y_0\in Y$ must retain at least one edge: otherwise, doubling $\Omega_0=\{P_{i_*}\}$ to $\Omega_0\times\{0,1\}$ with $T_{y_0}$ swapping the two copies and all other operators acting within each copy would satisfy the terminal system at $(P_{i_*},0)$ without fixing it under $T_{y_0}$. Since $v_{\mathrm{term}}=1$ and $L_{i_*}=A$, any two edges of the same color $y$ would still fold, so $\#\text{edges}_{\mathrm{term}}=m$. By the invariant $\#\text{loops}_{\mathrm{term}}+0+m=1+(d+m)-1=d+m$, the terminal loop list has size exactly $d$, hence forms a free basis $(l_1,\dots,l_d)$ of $A=F(J)$. Because loops are never deleted or merged in list multiplicity, at every intermediate stage total loops across all vertices never exceed $d$, and every loop created survives individually up to conjugation in $A$ into a distinct entry of $(l_1,\dots,l_d)$.

Now eliminate the unknown membership oracle $t^{-1}s\in L_i$ by branching over all finite execution traces of link eliminations and guessed same-color folds that keep total loop count at most $d$ and reach $v_{\mathrm{term}}=1$, zero links, one edge per color $y\in Y$, and $d$ terminal loops $(l_1,\dots,l_d)$. Termination of the finite branching tree is guaranteed because each fold decreases $\#\text{edges}$ by $1$ and each intervening link elimination decreases $\#\text{links}$ by $1$. On each qualifying terminal branch, impose the basis condition on $(l_1,\dots,l_d)$ over $A$: nothing when $d=0$; $l_1=a$ or $l_1=\inv{a}$ when $d=1$ ($J=\{a\}$); and when $d=2$ ($J=\{a,b\}$), Nielsen's commutator criterion~\cite[proof of Theorem~2.2]{silva-weil-orbits}, also stated in~\cite[proof of Proposition~9]{cef-2018},
\begin{equation}\label{eq:rank2-commutator}
  [l_1,l_2]=z\,[a,b]^{\pm1}\,z^{-1}
\end{equation}
with a fresh variable $z\in A$ and a two-way sign choice. At each guessed fold in the trace with discrepancy $h=t^{-1}s$ at a vertex currently carrying $k\in\{0,1,2\}$ loops, impose:
\begin{itemize}
  \item $h=1$ if $k=0$;
  \item $[h,l]=1$ if $k=1$ (where $l$ is the single loop currently at that vertex);
  \item no equation if $k=2$ (possible only when $d=2$).
\end{itemize}

Necessity on a genuine run for a generating tuple holds because $L_i$ is trivial for $k=0$ and cyclic for $k=1$. For sufficiency, let any assignment in $A$ satisfy the equations of a qualifying branch. By~\eqref{eq:rank2-commutator} (or its $d\le1$ counterpart), $(l_1,\dots,l_d)$ is a free basis of $A$. For any $k=1$ fold along the branch, its loop $l$ is conjugate in $A$ to one of the terminal basis elements $l_1,\dots,l_d$ and is therefore primitive in $A$; extending $l$ to a basis of $A$ shows by reduced normal forms that its centralizer in $A$ is precisely $\langle l\rangle$, so $[h,l]=1$ forces $h\in\langle l\rangle=L_i$. For any $k=2$ fold ($d=2$), the two loops at that vertex undergo identical subsequent conjugations into $(l_1,l_2)$, so they already form a basis of $A$ and $h\in A=L_i$ holds automatically. Thus every fold step is valid in every action $(\Omega,A,\{T_y\})$, and at the terminal vertex $P_{i_*}$ the basis $(l_1,\dots,l_d)$ forces $A$ to fix $P_{i_*}$, all eliminated vertices $g_j P_{i_*}=P_{i_*}$ to coincide, and the surviving single $y$-edge $T_y(s_y P_{i_*})=t_y P_{i_*}$ of each color $y\in Y$ to force $T_y(P_{i_*})=P_{i_*}$. Hence the evaluated rows generate $F$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:bounded}]
For each of the finitely many choices of row patterns (up to cost $R_2\max(1,B)$ per row from Corollary~\ref{cor:pack}(2)), output patterns (of total cost at most $B$), DFA boundary transitions in $\mathcal{M}$, noncrossing $\Sigma_Y$-pairings, and qualifying fold traces from Lemma~\ref{lem:fold}, test satisfiability of the combined existential equation system with rational constraints over $A=F(J)$: directly at $\varepsilon$ when $d=0$, and by Diekert, Guti{\'e}rrez, and Hagenah~\cite[Theorem~2]{dgh-2005} when $d\in\{1,2\}$ (or by linear equations with ultimately periodic unary constraints for $d=1$). Any satisfying assignment yields an $n$-tuple of reduced rows generating $F$, which defines an automorphism $f\in\Aut(F)$ by Hopficity of $F_n$ whose reduced tuple image has cost at most $B$ and is accepted by $\mathcal{M}$. Conversely, Corollary~\ref{cor:pack}(2) and Lemma~\ref{lem:fold} guarantee that any witness $e\in\Aut(F)$ yields a satisfying assignment on at least one branch.
\end{proof}

\begin{remark}[The rank restriction in Lemma~\ref{lem:fold}]\label{rem:why-two}
When $|J|\ge3$, two loops $l',l''$ sitting together at an intermediate vertex can survive into two of the $|J|$ terminal basis elements and thus generate a proper rank-two free factor $\langle l',l''\rangle<A$, so $h\in\langle l',l''\rangle$ is no longer vacuous and becomes a variable rank-two subgroup-membership constraint; simultaneously, terminal generation of $F_d$ for $d\ge3$ loses the single-commutator equation~\eqref{eq:rank2-commutator}. Note also that without the terminal basis equation ensuring primitivity of $l$, the $k=1$ commutation test $[h,l]=1$ would fail even for $l=a^2$ and $h=a\notin\langle a^2\rangle$.
\end{remark}

\section{Gap insertions, window weight bounds, and common base return}\label{sec:window}

To test boundedness of window costs on a fixed coordinate set $J\subseteq X$ and to test simplicity of regular languages in Section~\ref{sec:marking}, we use an insertion grammar on word gaps (developing the uncompressed gap description of reduced bases in the companion Lean library discussed in Section~\ref{sec:checks}; for the classical cutvertex context see~\cite[p.~1, n.~1]{dicks-2017}, and compare Ciobanu, Elder, and Ferov~\cite[\S5]{cef-2018}). Call $g\in F$ \emph{simple} if $g$ lies in some proper free factor of $F$, and \emph{filling} otherwise.

\subsection{Simultaneous gap insertions}\label{subsec:gaps}

Let $\mathcal{D}_X=\Sigma_X\sqcup\{*\}$. For a word $w=z_1\cdots z_m\in\mathcal{R}_X$, its $m+1$ cut positions $w=l r$ carry the gap sequence
\[
  (*,z_1),\ (\inv{z}_1,z_2),\ \dots,\ (\inv{z}_{m-1},z_m),\ (\inv{z}_m,*)\in\mathcal{G}_X=\mathcal{D}_X^2
\]
(and $(*,*)$ when $w=\varepsilon$), where the first coordinate is the first letter of $\inv{l}$ (or $*$ if $l=\varepsilon$) and the second is the first letter of $r$ (or $*$ if $r=\varepsilon$). Thus $w$ is freely reduced if and only if no gap has the form $(z,z)$ with $z\in\Sigma_X$.

Fix a signed pivot $p\in\Sigma_X$ and a bit vector $\epsilon\colon\mathcal{D}_X\to\{0,1\}$ satisfying $\epsilon(p)=\epsilon(\inv{p})=0$. Define the gap substitution $\sigma_{p,\epsilon}\colon\mathcal{G}_X^*\to\mathcal{G}_X^*$ sending each gap $(x,y)$ to $(x,y)$ if $\epsilon(x)=\epsilon(y)$, to $(x,p)(\inv{p},y)$ if $\epsilon(x)=1$ and $\epsilon(y)=0$, and to $(x,\inv{p})(p,y)$ if $\epsilon(x)=0$ and $\epsilon(y)=1$. On strings, inserting $p^{\epsilon(x)-\epsilon(y)}$ at every gap $(x,y)$ of $w=z_1\cdots z_m$ telescopes to
\[
  p^{\epsilon(*)-\epsilon(z_1)}z_1 p^{\epsilon(\inv{z}_1)-\epsilon(z_2)}\cdots z_m p^{\epsilon(\inv{z}_m)-\epsilon(*)}
  = p^{\epsilon(*)}\,\phi_{p,\epsilon}(z_1)\cdots\phi_{p,\epsilon}(z_m)\,p^{-\epsilon(*)},
\]
where $\phi_{p,\epsilon}\in\Aut(F)$ fixes $p$ and sends each $z\in\Sigma_X\setminus\{p,\inv{p}\}$ to $p^{-\epsilon(z)}z p^{\epsilon(\inv{z})}$ (whose inverse replaces $p$ by $\inv{p}$). Writing $\Phi_{p,\epsilon}=\conj_{p^{\epsilon(*)}}\circ\phi_{p,\epsilon}\in\Aut(F)$ (with inverse $\Phi_{p,\epsilon}^{-1}(u)=p^{-\epsilon(*)}\phi_{\inv{p},\epsilon}(u)p^{\epsilon(*)}$), notice that $\sigma_{p,\epsilon}$ preserves the chain-consistency invariant $x_0=*$, $y_m=*$, $x_k=\inv{y}_{k-1}$ ($1\le k\le m$) on arbitrary gap sequences. Consequently, emitting the second coordinate of each gap (mapping $*\mapsto\#$) after any sequence of substitutions $\sigma_{p_t,\epsilon_t}$ starting from a seed of single-letter gap lists $(*,s_r)(\inv{s}_r,*)$ always produces words evaluating in $F$ to the image of $(s_r)$ under the composite automorphism $\Phi_{p_k,\epsilon_k}\circ\cdots\circ\Phi_{p_1,\epsilon_1}\in\Aut(F)$; checking absence of $(z,z)$ ($z\in\Sigma_X$) at final emission guarantees that the emitted strings are literally their freely reduced spellings.

\begin{lemma}[Completeness of gap insertions for bases and simple words]\label{lem:gap}
In every finite rank $n\ge0$, the freely reduced ordered basis $n$-tuples of $F(X)$ are precisely the reduced $n$-tuples obtained by applying common gap-insertion sequences to signed permutations of $X$. In every positive rank $n\ge1$, the freely reduced simple words of $F(X)$ are precisely the reduced words obtained by applying gap-insertion sequences to freely reduced words omitting at least one generator of $X$.
\end{lemma}

\begin{proof}
Soundness follows from $\Phi_{p,\epsilon}\in\Aut(F)$ and chain consistency. For completeness, ranks $n=0$ (empty basis) and $n=1$ (bases $(x_1),(\inv{x}_1)$ and sole simple word $\varepsilon$) need zero insertions. Assume $n\ge2$. We first verify a general shortening step: suppose $W$ is a tuple of freely reduced words using all $n$ generators of $X$, and $c\colon\mathcal{D}_X\to\{0,1\}$ is a coloring, nonconstant on $\mathcal{D}_X\setminus\{p\}$ for some $p\in\Sigma_X$, such that every gap $(x,y)$ of $W$ with $c(x)\neq c(y)$ has $p\in\{x,y\}$. Define $c'$ by setting $c'(p)=c(\inv{p})$ and $c'(z)=c(z)$ for $z\neq p$. Every gap $(x,y)$ of $W$ with $c'(x)\neq c'(y)$ still contains $p$, for if $p\notin\{x,y\}$ then $c(x)=c'(x)\neq c'(y)=c(y)$ would force $p\in\{x,y\}$. If at least one differing gap remains under $c'$, keep $p$ as pivot and take $c'$. If no gap of $W$ differs under $c'$, then since $c'$ is nonconstant on $\mathcal{D}_X$ (as $c$ was nonconstant off $p$) and every generator of $X$ occurs in $W$, some inverse pair $\{q,\inv{q}\}$ must satisfy $c'(q)\neq c'(\inv{q})$ (otherwise equality across all gaps and inverse pairs would propagate $c'(*)$ to all of $\mathcal{D}_X$). Recolor $q$ to match $\inv{q}$, obtaining $c''$, and take $q$ as the new pivot: then every differing gap under $c''$ contains $q$, and since $q$ occurs as a gap direction in $W$ paired with a direction $z\neq q$ (as $W$ is reduced) having $c''(z)=c'(z)=c'(q)\neq c'(\inv{q})=c''(q)$, at least one differing gap exists. Complementing all bits if the final pivot $p_*$ currently has bit $1$ gives $\epsilon\colon\mathcal{D}_X\to\{0,1\}$ with $\epsilon(p_*)=\epsilon(\inv{p}_*)=0$, at least one differing gap in $W$, and every differing gap containing $p_*$.

At each differing gap $(x,y)$ of $w\in W$, either $y=p_*$ with $\epsilon(x)=1$, in which case we mark the occurrence of $p_*$ immediately to the right of the cut, or $x=p_*$ with $\epsilon(y)=1$, in which case we mark the occurrence of $\inv{p}_*$ immediately to the left of the cut. For a marked $p_*$, the gap $(\inv{p}_*,y')$ immediately after it satisfies $\epsilon(\inv{p}_*)=0$ and cannot differ (even if $y'=p_*$, $\epsilon(p_*)=0$), so $\epsilon(y')=0$; symmetrically, the gap $(x',\inv{p}_*)$ immediately before a marked $\inv{p}_*$ has $\epsilon(x')=0$. Because $w$ is reduced ($p_*\inv{p}_*$ and $\inv{p}_* p_*$ never occur) and these adjacent gaps do not differ, no letter is marked twice and no two marked letters are adjacent. Deleting all marked letters merges $(x,p_*)(\inv{p}_*,y')$ into $(x,y')$ with $\epsilon(x)=1\neq0=\epsilon(y')$ (so $x\neq y'$), and $(x',\inv{p}_*)(p_*,y)$ into $(x',y)$ with $\epsilon(x')=0\neq1=\epsilon(y)$ (so $x'\neq y$). Thus the shortened tuple $W'$ is freely reduced, has $|W'|<|W|$, and satisfies $\sigma_{p_*,\epsilon}(W')=W$.

To construct $(c,p)$ via the right Cayley tree $T_X$ of $F$, fix $e\in\Aut(F)$ and $x_j\in X$. For a fixed $t\in F$ chosen below, color $g\in F$ by $1$ if $\red(e^{-1}(t g))$ starts with $x_j$, and $0$ otherwise. With $L_{e^{\pm1}}=\max_{x\in X}|e^{\pm1}(x)|$, adjacent vertices $g$ and $g z$ ($z\in\Sigma_X$) have preimages at distance at most $L_{e^{-1}}$; if their colors differ, the source geodesic between them crosses the unique boundary edge $(1,x_j)$, bounding $|e^{-1}(t g)|\le L_{e^{-1}}$ and $|g|\le L_e L_{e^{-1}}+|t|$. Hence only finitely many edges of $T_X$ change color. When both colors occur, choose a vertex $v\in F$ of maximum depth $|v|$ possessing an outward edge $(v,v z)$ ($|v z|=|v|+1$) whose endpoints have different colors. Every outward cone at $v$ is then monochromatic; assign $*$ the color of $v$, each outward direction $z$ at $v$ its cone color, and (when $v\neq1$) reserve the inward direction toward $1$ as $p$.

For any gap $e(u)=l r$ of $e(u)$ ($u\in\mathcal{R}_X$) avoiding the inward direction at $v$, the vertices $g_1=v\inv{l}$ and $g_2=v r$ carry the assigned colors of the two gap directions and satisfy $e^{-1}(t g_2)=e^{-1}(t g_1)\,u$.
\begin{itemize}
  \item \emph{Simple words:} Suppose $w\in\mathcal{R}_X$ is simple and uses all $n$ generators (so $w\neq\varepsilon$). Write $w=e(u)$ with $u\in\mathcal{R}_{X\setminus\{x_j\}}$ and take $t=1$. Both colors occur ($g=1$ has color $0$; $g=e(x_j)$ has color $1$). Because $u$ omits $x_j$, right multiplication by $u$ in $F$ never crosses $(1,x_j)$, so every gap of $w$ avoiding the inward direction has equal colors. If $v\neq1$, the inward direction $p$ works directly. If $v=1$, all gaps of $w$ have equal colors; reserve $p=w_1$ (which shares the color of $*$ via the initial gap $(*,w_1)$), while the color-changing outward edge at $v=1$ witnesses nonconstancy off $p$. Induction on $|w|$ reaches a reduced word omitting a generator.
  \item \emph{Bases:} Suppose $W=(e(x_1),\dots,e(x_n))$ has $|e(x_j)|\ge2$ for some $j$, and take $t$ to be the first letter of $\red(e(x_j))$. Then $W$ uses all $n$ generators, $g=\inv{t}$ has color $0$ ($e^{-1}(1)=1$), and $g=\inv{t}e(x_j)$ has color $1$ ($e^{-1}(e(x_j))=x_j$). For $k\neq j$, right multiplication by $x_k$ never crosses $(1,x_j)$. For $k=j$, crossing $(1,x_j)$ along a single $x_j$-step forces $e^{-1}(t v\inv{l})=1$ and $e^{-1}(t v r)=x_j$, i.e., $v\inv{l}=\inv{t}$ and $v r=\inv{t}e(x_j)$. Since the gap avoids the inward direction, $|v\inv{l}|+|v r|=2|v|+|e(x_j)|$, whereas $|\inv{t}|+|\inv{t}e(x_j)|=1+(|e(x_j)|-1)=|e(x_j)|$, forcing $v=1$, $l=t$, and $r=\inv{t}e(x_j)\neq\varepsilon$. At the root $v=1$, this unique color-changing cut $(x,y)=(\inv{t},\operatorname{first}(r))$ has two distinct letter directions of opposite colors $0$ and $1$; reserving whichever of $\{x,y\}$ matches the color of $*$ leaves the other differing from $*$ and ensures that the sole differing gap contains the reserved direction. Induction on $|W|$ terminates at $|W|=n$, a signed permutation.
\end{itemize}
\end{proof}

\subsection{Deciding bounded window weights}\label{subsec:weight-test}

Given any finite automaton over $\Sigma_X\sqcup\{\#\}$ with state set $Q$, each suffix $(\sigma_{t+1},\dots,\sigma_k,\text{emit})$ of gap substitutions followed by second-coordinate emission determines a finite relation table $\mathcal{G}_X\to\mathcal{P}(Q\times Q)$. At emission give every diagonal gap $(z,z)$ for $z\in\Sigma_X$ the empty relation, and emit the second coordinate on the other gaps, with $*$ mapped to $\#$. The automaton can absorb the final separator if it is not part of the desired encoding. Starting from this table, prepending $\sigma_{p,\epsilon}$ composes relations along $\sigma_{p,\epsilon}(\gamma)\in\mathcal{G}_X\cup\mathcal{G}_X^2$; closing under the finitely many substitutions in $\mathcal{P}(\mathcal{G}_X\times Q\times Q)$ decides whether any seed is accepted, and in particular decides regular intersection for both basis tuples and simple words (whose seeds omitting some $x_j$ form a regular language of reduced gap strings).

To test boundedness of $\cost_J$ on windows of $H$ for a fixed subset $J\subseteq X$, fix an ordered pair of basis indices $(i,j)\in\{1,\dots,n\}^2$ (allowing $i=j$) and start from the $4$-gap seeds $(*,s_1)(\inv{s}_1,*)(*,s_2)(\inv{s}_2,*)$ corresponding to entries $(i,j)$ of all signed permutations of $X$. Construct a nondeterministic finite automaton $\mathcal{W}_{H,J}$ over $\Sigma_X\sqcup\{\#\}$ with transition weights in $\{0,1\}$ that reads $w_1\#w_2\#$: on $w_1$ it checks free reduction, $w_1\neq\varepsilon$, and cyclic reduction ($\operatorname{last}(w_1)\neq\inv{\operatorname{first}(w_1)}$) with weight $0$; on $w_2$ it checks free reduction while nondeterministically selecting one contiguous interval $v$ recognized by the factor automaton of $P_H\subseteq\mathcal{R}_X$ from Corollary~\ref{cor:pack}(1) (without restarting once $v$ ends), assigning weight $1$ to each $\Sigma_Y$-letter inside $v$ and weight $0$ to $\Sigma_J$-letters inside $v$ and all letters outside $v$. For soundness, the substitutions act on the full signed basis. Even if some omitted rows require reduction, the two emitted rows are reduced and belong to that same basis after reduction. Conversely every eligible basis has a simultaneous derivation by Lemma~\ref{lem:gap}. Hence the accepted weights across all pairs $(i,j)$ are precisely the values $\cost_J(v)$ over all windows $v$ of $H$.

\begin{lemma}[Decidability and ceiling for gap-substitution weights]\label{lem:weight}
For any $\{0,1\}$-weighted finite automaton $\mathcal{W}$ with $h$ states over $\Sigma_X\sqcup\{\#\}$, it is decidable whether the weights of runs accepted on $4$-gap seeds across all gap-insertion sequences are bounded above, and when bounded an explicit upper bound $K$ is computable.
\end{lemma}

\begin{proof}
Let $g=|\mathcal{G}_X|=(2n+1)^2$. Refine each suffix summary $S$ to assign to every $(\gamma,q_1,q_2)\in\mathcal{G}_X\times Q^2$ the subset $S(\gamma,q_1,q_2)\subseteq\{0,+\}$ of achievable subrun weight flags ($0$ for weight zero, $+$ for strictly positive weight). Prepending $\sigma_{p,\epsilon}$ updates summaries via Boolean disjunction $f_1\vee f_2\in\{0,+\}$ over midpoint states $q_{\mathrm{mid}}\in Q$ on binary splits $\sigma_{p,\epsilon}(\gamma)=\gamma_1\gamma_2$. There are at most $T=4^{g h^2}$ summaries, and hence at most $N=T g h^2$ keys $(S,\gamma,q_1,q_2)$.

In any accepting run on a $4$-gap seed, prune all weight-zero subtrees from the four derivation trees and label each remaining node at level $t$ by its key $(S_t,\gamma,q_{\mathrm{start}},q_{\mathrm{end}})$. Call a node a \emph{binary positive fork} if both of its children carry positive weight. If every root-to-leaf path in each of the four pruned trees contains at most $N$ binary positive forks, then each tree has at most $2^N$ positive-weight leaves (each emitting a single symbol of weight at most $1$), bounding the total run weight by $K_{\max}=4\cdot 2^N$. Conversely, if some root-to-leaf path contains more than $N$ binary positive forks, two such forks at levels $t_1<t_2$ share the exact same key $(S,\gamma,q_1,q_2)$. Repeating the intervening substitution block $\Pi=(\sigma_{t_1+1},\dots,\sigma_{t_2})$ arbitrarily many times preserves the suffix summary $S$ at every repetition, allowing the positive sibling branch inside each copy of $\Pi$ and all other active branches at level $t_1$ to complete with their original state endpoints and positivity flags, producing accepted runs of arbitrarily large weight. Thus boundedness holds if and only if no accepted run has weight at least $K_{\max}+1$, which is decided by coupling $\mathcal{W}$ to a $(K_{\max}+2)$-state saturating counter and running ordinary summary closure.
\end{proof}

\subsection{Returning to the based subgroup}\label{subsec:based-return}

\begin{lemma}[Simultaneous subgroup conjugation bound]\label{lem:based-return}
Let $H=\langle h_1,\dots,h_p\rangle\le F$ have $s_H=\sum_{i=1}^p|h_i|$, and suppose every window $v$ of $H$ satisfies $\cost_J(v)\le K$. Then for every $e\in\Aut(F)$ there exists a single element $t\in H$ such that for all $w\in F$,
\begin{equation}\label{eq:bound}
  e(w)\in H\quad\Longrightarrow\quad
  t\,e(w)\,t^{-1}\in H
  \quad\text{and}\quad
  \cost_J(t\,e(w)\,t^{-1})\le 2s_H + K|w|.
\end{equation}
\end{lemma}

\begin{proof}
If $n=0$, $t=1\in H$ satisfies~\eqref{eq:bound} trivially. Assume $n\ge1$, write $\red(e(x_1))=\inv{z}\,b_1 z$ with $b_1$ cyclically reduced, and set $b=\conj_z\circ e\in\Aut(F)$, so $(b(x_1),\dots,b(x_n))$ is an eligible basis. Choose $t\in H$ minimizing the freely reduced length of $x=\red(t\inv{z})$ in the coset $H\inv{z}$. Note that $t\in H$ implies $e(w)\in H\Leftrightarrow t e(w)t^{-1}\in H$.

Suppose $e(w)\in H$, write $\red(w)=y_1\cdots y_m$ ($m=|w|$, $y_k\in\Sigma_X$), and consider $g=\red(t e(w)t^{-1})=\red(x\,b(y_1)\cdots b(y_m)\,\inv{x})\in H$. Iterated free cancellation at joins decomposes $g$ as a literal concatenation $g=W_0 W_1\cdots W_m W_{m+1}$, where $W_0$ is a prefix of $x$, $W_{m+1}$ is a suffix of $\inv{x}$, and each $W_k$ ($1\le k\le m$) is a contiguous factor of $\red(b(y_k))$. Because $W_0$ is a prefix of $g\in H$, it reads a path in $\Gamma(H)$ from $o$ to some vertex $v$, which is also reached from $o$ by a reduced path $p_v$ with $|p_v|\le s_H$ by~\eqref{eq:sH-def}. Then $h_0=p_v\inv{W}_0\in H$, and writing $x=W_0 x_{\mathrm{rest}}$ gives $h_0 x=\red(p_v x_{\mathrm{rest}})\in H x=H\inv{z}$; minimality of $|x|$ forces $|W_0|+|x_{\mathrm{rest}}|\le |p_v|+|x_{\mathrm{rest}}|$, so $|W_0|\le s_H$. Applying the same estimate to $\inv{W}_{m+1}$ (a prefix of $x$ and of $\inv{g}\in H$) yields $|W_{m+1}|\le s_H$. Finally, for each $1\le k\le m$, either $y_k\in X$ so $W_k$ is a window of $H$, or $y_k=\inv{x}_j\in X^{-1}$ so $\inv{W}_k$ is a contiguous factor of $\red(b(x_j))$ and of $\inv{g}\in H$, hence a window of $H$; in either case $\cost_J(W_k)\le K$. Summing $\cost_J$ across the literal concatenation $W_0\cdots W_{m+1}$ proves~\eqref{eq:bound}.
\end{proof}

When $f(H)$ has window bound $K$ for $J_d=\{x_1,\dots,x_d\}$ with $d\le2$, Lemma~\ref{lem:based-return} applied to $f\circ e$ on $f(H)$ gives the forward implication in the following test. Since $\problem(U,H)$ is equivalent to $\problem(U,f(H))$, it holds exactly when Theorem~\ref{thm:bounded} accepts $(U,J_d,B,\mathcal{M}_{f(H)})$ with budget $B=2s\,s_{f(H)}+K|U|$ and the product DFA $\mathcal{M}_{f(H)}$ testing membership of each entry in $\Gamma(f(H))$. The reverse implication uses $f^{-1}$ on any accepted tuple. When $d=0$, $\cost_\varnothing(w)=|w|$, so~\eqref{eq:bound} bounds ordinary reduced length and bounded enumeration with Whitehead's tuple algorithm produces a finite list of automorphic tuple images meeting every successful orbit up to common conjugation in $H$.

\section{Coordinate discovery via carrying free factor systems}\label{sec:marking}

Assume $0\le d<n$ (so $n\ge1$). To decide whether some unknown marking $f\in\Aut(F)$ makes the window costs of $f(H)$ bounded for $J_d=\{x_1,\dots,x_d\}$ without an infinite search on negative inputs, we relate bounded windows to simple conjugacy classes in $H$.

\begin{lemma}[Necessary carrying condition]\label{lem:carry}
Let $J\subseteq X$ with $|J|<n$. If the window costs of $H\le F$ are bounded for $J$, then every simple element of $H$ is conjugate in $F$ to an element of $A=F(J)$.
\end{lemma}

\begin{proof}
The identity $1\in A$ is trivial. Suppose $1\neq h\in H$ is simple (forcing $n\ge2$), so $h=\alpha(u)$ for some $\alpha\in\Aut(F)$ and $1\neq u\in F(X\setminus\{x_n\})$. Write $\red(\alpha(x_1))=\inv{c}\,b_1 c$ with $b_1$ cyclically reduced, and for each $k\ge1$ define $\sigma_k\in\Aut(F)$ fixing $x_1,\dots,x_{n-1}$ and mapping $x_n\mapsto u^k x_n$. Set $\beta_k=\conj_c\circ\alpha\circ\sigma_k\in\Aut(F)$. For every $k\ge1$, $\beta_k(x_1)=b_1$ is cyclically reduced, so $(\beta_k(x_1),\dots,\beta_k(x_n))$ is an eligible basis, while $\beta_k(x_n)=c\,h^k\,\alpha(x_n)\inv{c}$. Writing $\red(h)=r w\inv{r}$ with $w\neq\varepsilon$ cyclically reduced, $\red(h^k)=r w^k\inv{r}\in H$, and free reduction of $(c r)\,w^k\,(\inv{r}\alpha(x_n)\inv{c})$ cancels at most $C=|\red(c r)|+|\red(\inv{r}\alpha(x_n)\inv{c})|$ letters from the ends of $w^k$ independently of $k$. For $k|w|>C$, the surviving interior factor $v_k$ of $w^k$ is a window of $H$. Boundedness of $\cost_J(v_k)$ as $k\to\infty$ forces $\cost_J(w)=0$, so $w\in F(J)$ and $h=r w\inv{r}$ is conjugate into $A$.
\end{proof}

\begin{lemma}[Transfer of bounded window cost]\label{lem:transfer}
Let $J,J'\subseteq X$ satisfy $|J|<n$ and $|J'|\le n$. Suppose the window costs of $H\le F$ are bounded by $K$ for $J$, and $f\in\Aut(F)$ sends every simple element of $H$ to a conjugate of an element of $A'=F(J')$. Then the window costs of $f(H)$ are uniformly bounded for $J'$.
\end{lemma}

\begin{proof}
Consider first the $J$-subgraph $\Gamma_J\subseteq\Gamma(H)$ retaining only edges labeled in $\Sigma_J$. In each connected component $C$ of $\Gamma_J$, pick a vertex $v\in V(C)$ and a path $\gamma_v$ in $\Gamma(H)$ from $o$ to $v$. The loop group $L_v=\pi_1(C,v)$ satisfies $L_v\le F(J)$ and $\gamma_v L_v\inv{\gamma}_v\le H$. Because $|J|<n$, $F(J)$ is a proper free factor of $F$, so every element of $\gamma_v L_v\inv{\gamma}_v$ belongs to $H$ and is simple in $F$; by hypothesis, every element of $f(L_v)=f(\gamma_v)^{-1}f(\gamma_v L_v\inv{\gamma}_v)f(\gamma_v)$ is conjugate into $A'$.

We claim that $f(L_v)$ lies inside a \emph{single} conjugate $r_v A' r_v^{-1}$. This is immediate if $f(L_v)=\{1\}$. Otherwise pick $1\neq m_1\in f(L_v)$ and conjugate by $r_0\in F$ so that $1\neq m'_1=r_0^{-1}m_1 r_0\in A'$. If $r_0^{-1}f(L_v)r_0$ contained an element $m'_2\notin A'$, then $m'_2=r a_2 r^{-1}$ with $1\neq a_2\in A'$ and $r\notin A'$. Writing $r=\alpha_1 r_*\alpha_2$ ($\alpha_1,\alpha_2\in A'$) in the free product $F=A'*F(X\setminus J')$ so that the first and last free-product syllables of $r_*$ lie in $F(X\setminus J')\setminus\{1\}$, and conjugating both $m'_1$ and $m'_2$ by $\alpha_1^{-1}\in A'$, we obtain $a'_1=\alpha_1^{-1}m'_1\alpha_1\in A'\setminus\{1\}$ and $\alpha_1^{-1}m'_2\alpha_1=r_*(\alpha_2 a_2\alpha_2^{-1})r_*^{-1}$ inside $(r_0\alpha_1)^{-1}f(L_v)(r_0\alpha_1)$, whose product $a'_1 r_*(\alpha_2 a_2\alpha_2^{-1})r_*^{-1}$ is cyclically reduced in free-product normal form of syllable length at least $4$ and hence cannot be conjugate into $A'$, a contradiction. Thus $f(L_v)\le r_v A' r_v^{-1}$, giving $\cost_{J'}(f(u))\le 2|r_v|$ for all $u\in L_v$. Fixing spanning-tree connectors in each of the finitely many components of $\Gamma_J$ yields a constant $M_J$ bounding $\cost_{J'}(f(p))$ for every reduced path $p$ in $\Gamma_J$. Since any window $w$ of $H$ reads a path in $\Gamma(H)$ with at most $K$ edges in $\Sigma_{X\setminus J}$, splitting $w$ at those edges gives $\cost_{J'}(f(w))\le K L_f+(K+1)M_J=:M_1$, where $L_h=\max_{x\in X}|h(x)|$ for $h\in\Aut(F)$.

Next, for $g=f^{-1}\in\Aut(F)$, put $D_g=L_g L_{g^{-1}}$. For any geodesic $[u_0,u_m]$ in the right Cayley tree $T_X$, mapping the vertices of the target geodesic $\sigma=[g(u_0),g(u_m)]$ back by $g^{-1}$ and connecting consecutive preimages by geodesics of length at most $L_{g^{-1}}$ yields a walk in $T_X$ from $u_0$ to $u_m$ that covers $[u_0,u_m]$; thus every vertex $u_k\in[u_0,u_m]$ lies within $L_{g^{-1}}$ of some preimage vertex, so $g(u_k)$ lies within $L_g L_{g^{-1}}=D_g$ of $\sigma$. Projecting the image endpoints of any subsegment $[u_a,u_b]\subseteq[u_0,u_m]$ to their closest points on $\sigma$ shows that deleting at most $D_g$ letters from each end of $\red(g(w'))$ for any factor $w'$ of a reduced word $W$ leaves a contiguous factor of $\red(g(W))$ or $\inv{\red(g(W))}$. If the projections coincide the subsegment image has length at most $2D_g$, so we may leave the empty factor.

Now let $w'$ be a window of $f(H)$, occurring as a factor of $h'\in f(H)$ and of row $b'_j$ in an eligible basis $(b'_1,\dots,b'_n)$ with $b'_i$ cyclically reduced. Write $\red(g(b'_i))=\inv{c}\,b_i c$ with $b_i$ cyclically reduced; then $\red(g((b'_i)^2))=\inv{c}\,b_i^2 c$, and closest-point projection of $g(b'_i)=\inv{c}\,b_i c$ onto the geodesic $[1,\inv{c}\,b_i^2 c]$ lands at $\inv{c}\,b_i$ at distance $|c|\le D_g$. Conjugating $(g(b'_1),\dots,g(b'_n))$ by $c$ produces an eligible basis $(b_1,\dots,b_n)$ while trimming or altering $\red(g(b'_j))$ by at most $|c|\le D_g$ letters at each end. Take the common surviving interval, allowing the empty interval if the trims meet. Thus deleting at most $2D_g$ letters from each end of $u=\red(g(w'))$ leaves a middle word $u_*$ that is simultaneously a factor of $\red(g(h'))^{\pm1}\in H$ and of $b_j^{\pm1}$ (inverting $b_j$ preserves eligibility, even if $j=i$), so $u_*$ is a window of $H$. Writing $u=\ell u_* r$ with $|\ell|,|r|\le 2D_g$ and applying $f$ gives $\cost_{J'}(w')\le 4D_g L_f + M_1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sub}(1)]
Recall that a \emph{free factor system} $\mathcal{F}=\big\{[F_1],\allowbreak\dots,\allowbreak[F_k]\big\}$ ($k\ge0$) consists of the conjugacy classes of nontrivial free factors in a common free-product splitting $F=F_1*\cdots*F_k*F_0$ (with $F_0$ unlisted and possibly trivial; $\mathcal{F}=\varnothing$ for $k=0$), partially ordered by $\mathcal{F}\sqsubseteq\mathcal{F}'$ when each $F_i$ is conjugate into some $F'_j$.

Write $r=\rk(\mathcal F)=\sum_i\rk(F_i)$ and similarly $r',k'$ for the larger system. Assign each $i$ to a $j$ for which $F'_j$ contains a conjugate of $F_i$. In the Schreier graph for $F'_j$ over a basis adapted to the old splitting, the corresponding coset has loops for a full basis of $F_i$. Indeed $g F_i g^{-1}\le F'_j$ gives these loops at $F'_j g$. Distinct assigned factors use disjoint labels, so these loops contribute their ranks additively. If $h$ new components receive no assignment then $r'-r\ge h$ and $k'-k\le h$. If $r'=r$ and $k'=k$, every assignment is one-to-one with equal ranks, hence equality of conjugacy classes by the free factor intersection property. Consequently $2r-k$ increases strictly at every strict step and lies between $0$ and $2n$. In rank one every nonidentity element is filling, so the list of nontrivial simple classes below stays empty. For any finite list of nontrivial conjugacy classes $[c_1],\dots,[c_t]$ in $F$, Feighn and Handel~\cite[Lemma~4.2]{feighn-handel-2018} compute the unique least free factor system $\mathcal{F}([c_1],\dots,[c_t])$ carrying $[c_1],\dots,[c_t]$ (returning $\{[F]\}$ of rank $n$ when no proper system carries them).

Initialize $t=0$ and $\mathcal{F}_0=\varnothing$. At stage $t$:
\begin{enumerate}
  \item If $\rk(\mathcal{F}_t)>d$, halt and report that $H$ does \emph{not} pass in dimension $d$. Indeed, if $f_0(H)$ had bounded window cost for $J_d$, Lemma~\ref{lem:carry} would place every simple element $c_1,\dots,c_t\in H\setminus\{1\}$ into a conjugate of the rank-$d$ factor $K_0=f_0^{-1}(F(J_d))$ (impossible for $d=0$ when $t\ge1$, and giving $\mathcal{F}_t\sqsubseteq\{[K_0]\}$ of rank $d$ for $d\ge1$).
  \item Otherwise $\rk(\mathcal{F}_t)\le d<n$. Choose disjoint coordinate subsets $I_1,\dots,I_k\subseteq J_d$ matching the ranks of $\mathcal{F}_t=\{[F_1],\dots,[F_k]\}$, and recover an aligning marking $\mu_t\in\Aut(F)$ with $[\mu_t(F_r)]=[F(I_r)]$ ($1\le r\le k$) by enumerating $\Aut(F)$ and testing isomorphism of unpointed Stallings cyclic core graphs~\cite[Proposition~7.7]{kapovich-myasnikov-2002}.
  \item Set $H'=\mu_t(H)$ and test whether there exists a nonempty cyclically reduced word $w\in\Sigma_X^+$ that: (a)~labels a closed walk at some vertex of $\Gamma(H')$; (b)~does not lie wholly in $\Sigma_{I_r}^*$ for any $1\le r\le k$ (vacuous when $k=0$); and (c)~represents a simple element of $F$. Conditions~(a), (b), and cyclic reduction form a regular language over $\Sigma_X$, so intersection with the simple-word gap language is decidable by Lemma~\ref{lem:gap} and the summary algorithm of Section~\ref{subsec:weight-test}.
  \item If such a $w$ exists, recover one by enumerating words $w$ (testing simplicity by Lemma~\ref{lem:least-factor}), connect its vertex $v\in V(\Gamma(H'))$ to $o$ by a path $\gamma_v$ in $\Gamma(H')$ to obtain a simple element $c_{t+1}=\mu_t^{-1}(\gamma_v w\inv{\gamma}_v)\in H\setminus\{1\}$ not carried by $\mathcal{F}_t$ (since cyclic conjugates of elements of $F(I_r)$ lie in $\Sigma_{I_r}^*$), compute $\mathcal{F}_{t+1}=\mathcal{F}([c_1],\dots,[c_{t+1}])\sqsupset\mathcal{F}_t$, and repeat.
\end{enumerate}
Upon termination at $\rk(\mathcal{F}_t)\le d$, every nonidentity simple element of $\mu_t(H)$ has cyclic core in $\bigcup_{r=1}^k\Sigma_{I_r}^*\subseteq\Sigma_{J_d}^*$, hence is conjugate into $F(J_d)$. Run the fixed-coordinate window test of Lemma~\ref{lem:weight} on $\mu_t(H)$ with $J=J_d$. If it succeeds, output $\mu_t$ and the computed bound $K$; if it fails, no marking $f_0\in\Aut(F)$ can pass, because applying Lemma~\ref{lem:transfer} to $f_0(H)$ and $f=\mu_t\circ f_0^{-1}$ with $J=J'=J_d$ would force $\mu_t(H)$ to pass as well. The identity always belongs to $F(J_d)$. In the passing case with $d\le2$, Lemma~\ref{lem:based-return} and Theorem~\ref{thm:bounded} then decide $\problem(U,H)$.
\end{proof}

\section{Basis-power subgroups and contravariant finite observations}\label{sec:powers}

We next prove Theorem~\ref{thm:sub}(2). Fix positive integers $m_1,\dots,m_n\ge1$ and define the stretch map $\theta\colon F(X)\to F(X)$ on generators by $\theta(x_i)=x_i^{m_i}$. Because stretching a freely reduced word introduces no cancellation, $|\theta(z)|\ge |z|$ for all $z\in F$ and $\theta$ is an injective endomorphism.

For a signed multiplier $p\in\Sigma_X$ and a subset $S\subseteq\mathcal{D}_X=\Sigma_X\sqcup\{*\}$ with $p\in S$ and $\inv{p}\notin S$, define the based Whitehead automorphism $\psi_{p,S}\in\Aut(F)$ by $\psi_{p,S}(w)=p^{-[*\in S]}\tilde{\psi}_{p,S}(w)p^{[*\in S]}$, where $\tilde{\psi}_{p,S}(p)=p$ and $\tilde{\psi}_{p,S}(z)=p^{[z\in S]}z p^{-[\inv{z}\in S]}$ for $z\in\Sigma_X\setminus\{p,\inv{p}\}$. For a reduced word $w\in\mathcal{R}_X$, let $d_p(w)$ count occurrences of $p$ and $\inv{p}$ in $w$, and let $C_S(w)$ count the gaps $(x,y)$ of $w$ crossing $S$ (i.e., $[x\in S]\neq[y\in S]$, including both exterior gaps when $w\neq\varepsilon$, while $C_S(\varepsilon)=0$ for the single gap $(*,*)$); extend $d_p$ and $C_S$ additively to tuples.

\begin{lemma}[Based Whitehead length change]\label{lem:wh-length}
For every tuple $W=(w_1,\dots,w_s)$ of freely reduced words and every based Whitehead cut $(p,S)$, one has $|\psi_{p,S}(W)|-|W|=C_S(W)-d_p(W)$.
\end{lemma}

\begin{proof}
It suffices to check a single entry $w\in\mathcal{R}_X$. For $w=\varepsilon$, both sides vanish. For a pure multiplier power $w=p^{\pm k}$ ($k\ge1$), $\psi_{p,S}(w)=w$, $d_p(w)=k$, the $k-1$ interior gaps $(\inv{p},p)$ or $(p,\inv{p})$ all cross $S$, and exactly one of the two exterior gaps $(*,p^{\pm1})$ and $(p^{\mp1},*)$ crosses $S$, giving $C_S(w)=k$. Otherwise write $w=p^{k_0}y_1 p^{k_1}\cdots y_r p^{k_r}$ ($r\ge1$, $y_j\in\Sigma_X\setminus\{p,\inv{p}\}$, $k_j\in\ZZ$). Then $\psi_{p,S}(w)$ replaces each $p^{k_j}$ by $p^{k_j-\alpha_j+\beta_j}$ where $\alpha_j,\beta_j\in\{0,1\}$ are the $S$-membership bits of the bounding directions of block $j$. Whenever $y_{j+1}=\inv{y}_j$, we have $\alpha_j=[\inv{y}_j\in S]=[y_{j+1}\in S]=\beta_j$ and $k_j\neq0$, so adjacent nonmultiplier letters never cancel and the resulting expression is freely reduced. In each block $j$, direct inspection of $k_j=0$, $k_j\ge1$, and $k_j\le-1$ confirms that the number of $S$-crossings among the $|k_j|+1$ gaps of block $j$ equals $|k_j-\alpha_j+\beta_j|$. Summing over $0\le j\le r$ gives $|\psi_{p,S}(w)|-|w|=C_S(w)-d_p(w)$.
\end{proof}

\begin{proposition}[Orbit decision in coordinate powers with finite root observations]\label{prop:powers}
There is an algorithm which, given $n\ge0$, exponents $m_1,\dots,m_n\ge1$, a subset $J\subseteq X$, a homomorphism $\rho\colon F(X)\to Q$ into a finite group $Q$, a Boolean predicate $D\colon Q^s\to\{\mathrm{true},\mathrm{false}\}$, and a tuple $U=(u_1,\dots,u_s)$ in $F(X)$, decides whether there exist $e\in\Aut(F)$ and $Z=(z_1,\dots,z_s)\in F(J)^s$ satisfying
\[
  e(U)=\theta(Z)\qquad\text{and}\qquad D(\rho(z_1),\dots,\rho(z_s))=\mathrm{true}.
\]
\end{proposition}

\begin{proof}
First discard duplicate entries and identities from $U$, composing $D$ with the corresponding reinsertion of duplicates and identity observations. This is equivalent since $\theta$ is injective. For the empty tuple evaluate the resulting constant predicate. Use the shorter tuple for the rest of the proof, so Whitehead length on a set suffices.
Suppose $Z\in F(J)^s$ and a based Whitehead cut $(p,S)$ strictly shortens $\theta(Z)$, so $C_S(\theta(Z))<d_p(\theta(Z))$ by Lemma~\ref{lem:wh-length}. Since $C_S\ge0$, $p$ occurs in $\theta(Z)$ and hence $p\in\Sigma_J$; write $m_p$ for its stretch exponent, so $d_p(\theta(Z))=m_p\,d_p(Z)$. Define the rounded cut $T\subseteq\mathcal{D}_X$ by keeping $p\in T$, $\inv{p}\notin T$, $[*\in T]=[*\in S]$, and setting $[\inv{x}_i\in T]=[x_i\in T]=[x_i\in S]$ for every nonmultiplier $x_i$ with $m_i>1$ (keeping both bits of $x_i$ unchanged when $m_i=1$).

In each reduced entry $z=a_1\cdots a_L$ of $Z$, the $L+1$ boundary gaps between stretched runs of $\theta(z)$ have the same gap types as the gaps of $z$. Each occurrence $a_k$ of a generator $x_i\notin\{p,\inv{p}\}$ with $m_i>1$ and $[x_i\in S]\neq[\inv{x}_i\in S]$ owns at most one changed half-gap among those boundary gaps (namely $\inv{x}_i$) while contributing $m_i-1\ge1$ internal $S$-crossings inside $a_k^{m_i}$; meanwhile multiplier runs contribute $(m_p-1)d_p(z)$ internal $S$-crossings. Because a boundary gap can become newly crossing under $T$ only if at least one of its two half-gaps changed, summing over $Z$ yields
\begin{equation}\label{eq:round-ineq}
  C_T(Z) + (m_p-1)d_p(Z) \le C_S(\theta(Z)) < m_p\,d_p(Z),
\end{equation}
and hence $C_T(Z)<d_p(Z)$. Let $f=\psi_{p,T}\in\Aut(F)$. For a nonmultiplier $x_i$ set $a=[x_i\in T]-[*\in T]$ and $b=[\inv{x}_i\in T]-[*\in T]$. Then $f^r(x_i)=p^{ra}x_i p^{-rb}$, since $f$ fixes $p$. For $m_i>1$ we have $a=b$, so raising $f^{m_p}(x_i)$ to $m_i$ simply conjugates $x_i^{m_i}$ by $p^{m_p a}$. Together with the cases $m_i=1$ and $x_i=p^{\pm1}$ this gives
\begin{equation}\label{eq:stretch-commute}
  f^{m_p}\circ\theta = \theta\circ f.
\end{equation}
Furthermore, $p\in\Sigma_J$ implies $f(F(J))=F(J)$, and since nonmultiplier counts are unchanged in $\red(f(Z))$, we have $|\theta(f(Z))|-|\theta(Z)|=m_p(C_T(Z)-d_p(Z))<0$.

Now form the finite directed state graph on $\operatorname{Hom}(F(X),Q)\cong Q^X$ (of size $|Q|^n$) with transitions $\rho'\mapsto\rho'\circ f^{-1}$ for every rounded move $f=\psi_{p,T}$ with $p\in\Sigma_J$. By~\eqref{eq:stretch-commute} and its inverse $f^{-m_p}\circ\theta=\theta\circ f^{-1}$, $(e,Z)$ witnesses $e(U)=\theta(Z)$ and $D(\rho'(Z))$ if and only if $(f^{m_p}\circ e,\,f(Z))$ witnesses $(f^{m_p}\circ e)(U)=\theta(f(Z))$ and $D((\rho'\circ f^{-1})(f(Z)))$. Compute the set $\mathcal{R}(\rho)\subseteq\operatorname{Hom}(F(X),Q)$ reachable from $\rho$. If any solution exists, choosing one across $\rho'\in\mathcal{R}(\rho)$ minimizing $|\theta(Z)|=|e(U)|$ forces $|\theta(Z)|\le |U|$: otherwise the local minimum criterion for the based Whitehead algorithm~\cite[\S1 and Theorem~3.3]{dicks-2017} between $e(U)$ and $U$ would supply a strictly shortening cut $(p,S)$ on $\theta(Z)$, and its rounded move $f$ would produce a strictly shorter stretched witness at $\rho'\circ f^{-1}\in\mathcal{R}(\rho)$. Since $|Z|\le|\theta(Z)|\le |U|$, enumerating all $\rho'\in\mathcal{R}(\rho)$ and all $Z\in F(J)^s$ with $|Z|\le |U|$, checking $D(\rho'(Z))$, and deciding whether $U$ and $\theta(Z)$ share an $\Aut(F)$-orbit by Whitehead's based tuple algorithm decides the predicate exactly.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sub}(2)]
We first recognize whether $H=\langle h_1,\dots,h_p\rangle\le F$ has a finite-index overgroup $K\ge H$ ($[K:H]<\infty$) automorphic to a coordinate power subgroup. If $H=\{1\}$, torsion-freeness of $F$ leaves $K=\{1\}$ as the sole finite-index overgroup (which equals $\langle x^{m_x}:x\in\varnothing\rangle$ with $J=\varnothing$). If $H\neq\{1\}$, decompose $\Gamma(H)=T_H\cup_{v_H}\Core(H)$ into its leafless cyclic core $\Core(H)$ and the reduced stem $T_H$ (labeled $w_{\mathrm{tail}}$) from $o_H$ to $v_H$. By Silva and Weil~\cite[Proposition~1.4]{silva-weil-ext}, for any overgroup $K\ge H$ with $[K:H]=d_{\mathrm{cov}}<\infty$, the stem labels agree and the core map $p\colon\Core(H)\to\Core(K)$ is a $d_{\mathrm{cov}}$-sheeted topological covering preserving vertex degrees and incident edge labels bijectively at $v_H\mapsto v_K$. All finite-index overgroups $K\ge H$ are therefore finite in number and effectively enumerable by partitioning $V(\Core(H))$, retaining folded quotients covered by $\Core(H)$, and reattaching $T_H$.

For each candidate overgroup $K$, compute the abelianized lattice $\Lambda=\ab(K)\le\ZZ^n$, its rank $r=\rk(\Lambda)\in\{0,\dots,n\}$, and its index $\Delta=[\Lambda_{\mathrm{sat}}:\Lambda]\ge1$ in its saturation $\Lambda_{\mathrm{sat}}=(\Lambda\otimes_\ZZ\QQ)\cap\ZZ^n$ via Smith normal form. Because every $\beta\in\Aut(F)$ induces $\beta_{\ab}\in\mathrm{GL}_n(\ZZ)$, if $\beta(K)=\langle x_{j_1}^{m_1},\dots,x_{j_k}^{m_k}\rangle$ ($m_i\ge1$), permuting coordinates puts $\{j_1,\dots,j_k\}=J_r=\{x_1,\dots,x_r\}$ with $k=r$ and $\prod_{i=1}^r m_i=\Delta$ (empty product $1$ for $r=0$). For each of the finitely many ordered factorizations $(m_1,\dots,m_r)\in(\ZZ_{\ge1})^r$ of $\Delta$, test whether the conjugacy classes of $K$ and $P_{m_1,\dots,m_r}=\langle x_1^{m_1},\dots,x_r^{m_r}\rangle$ lie in the same $\Aut(F)$-orbit by the subgroup orbit algorithm~\cite[Theorem~1.1(1)]{bfh}, announced by Gersten~\cite{gersten-1984} and proved by Kalajd\v{z}ievski as credited in~\cite[p.~2]{bfh}. For $r=0$ check $K=\{1\}$ directly, and in ambient rank one simply compare subgroups. Because $\Inn(F)\le\Aut(F)$, conjugacy-class equivalence holds if and only if $\beta(K)=P_{m_1,\dots,m_r}$ as based subgroups for some $\beta\in\Aut(F)$; when the test returns yes, recover an explicit $\beta\in\Aut(F)$ by enumerating $\Aut(F)$ and checking isomorphism of the pointed Stallings graphs $\Gamma(\beta(K))$ and $\Gamma(P_{m_1,\dots,m_r})$. If no candidate $(K,m_1,\dots,m_r)$ succeeds, $H$ is outside the class.

When $(K,m_1,\dots,m_r,\beta)$ succeeds, set $m_i=1$ for $i>r$ and $J=J_r$. Then $\beta(H)\le\theta(F(J))$ has finite index $d_{\mathrm{cov}}=[K:H]$. Divide maximal constant-letter runs of the generators of $\beta(H)$ by $m_i$ to obtain generators of the preimage subgroup $V=\theta^{-1}(\beta(H))\le F(J)$ of finite index $[F(J):V]=d_{\mathrm{cov}}$. Compute the finite left-coset space $\Omega_V=F(J)/V$ from $\Gamma_J(V)$ by identifying the right coset $Vg$ with $g^{-1}V$ (a left action by $x$ uses a right step by $x^{-1}$), let $Q=\operatorname{Sym}(\Omega_V)$, define $\rho\colon F(X)\to Q$ by left multiplication on $\Omega_V$ for $x\in J$ and $\rho(x)=\mathrm{id}_{\Omega_V}$ for $x\in X\setminus J$, and define $D(\pi_1,\dots,\pi_s)=\bigwedge_{t=1}^s(\pi_t(1\cdot V)=1\cdot V)$. Even when $V$ is non-normal in $F(J)$, a root $z\in F(J)$ satisfies $\rho(z)(1\cdot V)=1\cdot V$ if and only if $z\in V$. Since $\problem(U,H)\Leftrightarrow\problem(U,\beta(H))$, Proposition~\ref{prop:powers} decides $\problem(U,H)$ for every tuple $U$.
\end{proof}

\section{Dimensional separation and shortest automorphic images of powers}\label{sec:lengths}

We now construct the all-rank hierarchy separating dimensions $0,1,2$, prove Theorem~\ref{thm:profile} and Corollary~\ref{cor:oracle}, and establish Proposition~\ref{prop:gap} and Theorem~\ref{thm:exact}.

\subsection{Hamiltonian-turn rigid words and separation of target classes}\label{subsec:hierarchy}

Let $n\ge3$ and write $a=x_1$, $b=x_2$, $c=x_3$. Define the freely reduced positive words of length $2n+1$
\begin{equation}\label{eq:PQ-all-rank}
  P=x_1^2 x_2^2\cdots x_n^2 x_1,\qquad Q=x_2^2 x_3^2\cdots x_n^2 x_1^2 x_2.
\end{equation}

\begin{lemma}[Exclusion from eligible basis rows]\label{lem:rigid}
For every $n\ge3$, none of $P$, $\inv{P}$, $Q$, or $\inv{Q}$ occurs as a contiguous factor of any row of an eligible basis of $F(X)$.
\end{lemma}

\begin{proof}
The interior gaps of $P$ (and in reverse of $\inv{P}$) are $(\inv{x}_i,x_i)$ and $(\inv{x}_i,x_{i+1})$ ($1\le i\le n$, $x_{n+1}=x_1$), which form a single Hamiltonian cycle of length $2n$ on $\Sigma_X$; deleting any one vertex $p\in\Sigma_X$ leaves a connected graph on $\Sigma_X\setminus\{p\}$. The same holds for $Q$ and $\inv{Q}$ by shifting indices. Suppose $W\in\{P,\inv{P},Q,\inv{Q}\}$ occurs in row $b_j$ of an eligible basis $B=(b_1,\dots,b_n)$ with $b_i$ cyclically reduced. Since $|W|=2n+1>1$, $B$ is not a signed permutation, so Lemma~\ref{lem:gap} represents $B=\sigma_{p,\epsilon}(B')$ as a strict length-increasing gap insertion from a shorter basis $B'$ with $\epsilon(p)=\epsilon(\inv{p})=0$. Every gap of $B$ avoiding $p$ satisfies $\epsilon(x)=\epsilon(y)$, so connectivity of the interior turns of $W$ on $\Sigma_X\setminus\{p\}$ propagates $\epsilon(\inv{p})=0$ to $\epsilon(z)=0$ for all $z\in\Sigma_X$. If $\epsilon(*)=0$, then $B=B'$, contradicting $|B'|<|B|$; if $\epsilon(*)=1$, then $b_i=p\,b'_i\,\inv{p}$ starts with $p$ and ends with $\inv{p}$, contradicting cyclic reduction of $b_i$.
\end{proof}

For each integer $k\ge3$, consider the four target subgroups and input word
\begin{equation}\label{eq:families}
  \begin{aligned}
    B_k&=\langle P^k,Q^k\rangle,\qquad
    H_k=\langle c^k,B_k\rangle,\qquad
    C_k=\langle a^k,H_k\rangle,\\
    D_k&=\langle b^k,C_k\rangle,\qquad
    u_k=P^k\inv{Q}^k.
  \end{aligned}
\end{equation}

\begin{proposition}[Strict dimensional hierarchy and incomparability]\label{prop:hierarchy}
Let $n\ge3$ and $k\ge3$.
\begin{enumerate}
  \item $B_k$ passes in dimension~$0$; $H_k$ passes in dimension~$1$ and fails in dimension~$0$; $C_k$ passes in dimension~$2$ and fails in dimensions~$0$ and~$1$ (and still passes Theorem~\ref{thm:sub}(1) at $d=2$ after hiding coordinates by $c\mapsto b^r c$, $r\ge1$, where every pair of original coordinates fails); and $D_k$ fails in dimensions~$0$, $1$, and~$2$ in every marking.
  \item The word $u_k$ is cyclically reduced, filling in $F(X)$, and not a proper power, has non-quadratic multiplicity in every basis, and satisfies $\problem((u_k),G_k)$ and $\neg\problem((u_k),G_{k+1})$ for every family $G\in\{B,H,C,D\}$.
  \item For $n=3$, the pointed Stallings graph $\Gamma(D_k)$ has $17k-10$ vertices, $17k-6$ unoriented edges, rank~$5$, and a unique vertex of degree~$6$, whence $D_k$ has no proper finite-index overgroup and lies outside both classes of Theorem~\ref{thm:sub}.
  \item For $n\ge3$, the index-two subgroup $E_k\le\langle a^k,b^k,c^k\rangle$ of words whose $a^k$-syllable sum is even lies in the power-subgroup class of Theorem~\ref{thm:sub}(2) while failing the two-direction window test in every marking. Thus the two target classes of Theorem~\ref{thm:sub} are mutually incomparable.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(1), embed $B_k\le\langle P,Q\rangle$ and $H_k\le\langle c,P,Q\rangle$: the subdivided bouquets of $\{P,Q\}$ (incident directions $\{a,\inv{a},b,\inv{b}\}$ at $o$) and $\{c,P,Q\}$ (adding $\{c,\inv{c}\}$) are already folded. For $C_k$, take an oriented $a$-cycle of length $k$ on vertices $0,\dots,k-1$, attach loops $c$ and $Q$ at $0$, and attach from vertex~$2$ to vertex~$k-1$ a subdivided path labeled by $W_P$ obtained by stripping the initial $a^2$ and final $a$ from $P^k$. Because $k\ge3$, $W_P$ starts with $b$, ends with $x_n$, and contains an intact $P$; even at $k=3$ ($2=k-1$), its incident directions $\{b,\inv{x}_n\}$ at vertex~$2$ are disjoint from $\{a,\inv{a}\}$, so the graph is folded and contains $C_k$. In all three graphs, every reduced walk between attachment vertices either lies in the allowed coordinates ($\varnothing$, $\{c\}$, or $\{a,c\}$) or traverses a full path containing $P^{\pm1}$ or $Q^{\pm1}$. By Lemma~\ref{lem:rigid}, a window can meet at most two incomplete end segments of positive cost, so $B_k$, $H_k$, and $C_k$ pass in dimensions $0$, $1$, and $2$ (permuting $\{c\}$ or $\{a,c\}$ to $J_1$ or $J_2$). Conversely, $c^k\in H_k$, $\{a^k,c^k\}\subset C_k$, and $\{a^k,b^k,c^k\}\subset D_k$ are simple elements whose exponent vectors span sublattices of $\ZZ^n$ of ranks $1$, $2$, and $3$; Lemma~\ref{lem:carry} and abelianization rule out passing in any smaller dimension under any marking (and after $c\mapsto b^r c$, $a^k$ and $(b^r c)^k$ use all three coordinates $\{a,b,c\}$ in $\ZZ^n$, defeating every unaligned coordinate pair while Theorem~\ref{thm:sub}(1) recovers the marking).

For~(2), $P$ is positive starting and ending with $a$, while $\inv{Q}$ is negative starting and ending with $\inv{b}$, so $u_k=P^k\inv{Q}^k$ is cyclically reduced with exactly two cyclic sign changes; a $q$-th power ($q\ge2$) would have $0$ or at least $2q\ge4$ cyclic sign changes, so $u_k$ is not a proper power. If $u_k$ were simple, the slide construction of Lemma~\ref{lem:carry} on $u_k^m$ for large $m$ would embed an intact copy of $P$ into a row of an eligible basis, contradicting Lemma~\ref{lem:rigid}; hence $u_k$ is filling. Next, $\ab(u_k)=k\,\ab(P)-k\,\ab(Q)=(k,-k,0,\dots,0)\in\ZZ^n$, so in every basis some coordinate has nonzero exponent sum divisible by $k\ge3$ (hence unsigned occurrence count at least $3$), while $\ab(D_{k+1})\subseteq(k+1)\ZZ^n$ prevents any automorphism from mapping $u_k$ into $D_{k+1}\ge C_{k+1}\ge H_{k+1}\ge B_{k+1}$ because $(k+1)\nmid k$; meanwhile $\mathrm{id}_F(u_k)\in B_k\le H_k\le C_k\le D_k$.

For~(3), at $n=3$ form three $k$-cycles labeled $a^k,b^k,c^k$ sharing $o$ ($3k-2$ vertices, $3k$ edges), attach the trimmed $P^k$-path $W_P$ of length $7k-3$ (directions $b,\inv{c}$) from vertex~$2$ to vertex~$k-1$ of the $a$-cycle, and attach the analogous trimmed $Q^k$-path $W_Q$ of length $7k-3$ (directions $c,\inv{a}$) from vertex~$2$ to vertex~$k-1$ of the $b$-cycle. All incident labels are distinct, so this graph is $\Gamma(D_k)=\Core(D_k)$, with $(3k-2)+2(7k-4)=17k-10$ vertices, $3k+2(7k-3)=17k-6$ edges, and rank $5$. Because $o$ is the unique vertex of degree~$6$ (other vertices have degree $2$, $3$, or $4$), any topological covering $\Gamma(D_k)\to\Core(K)$ onto a finite-index overgroup $K\ge D_k$ has fiber size~$1$ over the image of $o$, forcing $K=D_k$; since $\rk(D_k)=5>3$, $D_k$ cannot be a power subgroup in $F_3$.

For~(4), $E_k$ has index~$2$ in $\langle a^k,b^k,c^k\rangle$, hence belongs to the class of Theorem~\ref{thm:sub}(2), yet contains the three simple elements $a^{2k},b^k,c^k$ of abelian rank~$3$, so Lemma~\ref{lem:carry} excludes $E_k$ from dimension~$2$ in every marking. Conversely $B_k$ is nontrivial and passes in dimension zero, so Lemma~\ref{lem:carry} precludes any nonidentity simple element in $B_k$. A nontrivial member of the power class contains a positive power of some basis element in the corresponding basis, by finite index. This is a nonidentity simple element since $n\ge3$. Thus $B_k$ is outside that class.
\end{proof}

\subsection{Proof of the power-length profile and oracle equivalence}\label{subsec:profile-proof}

\begin{proof}[Proof of Theorem~\ref{thm:profile}]
Each $z\in\Sigma_X$ induces a partial injection $\tau_z$ on $V(\Gamma)$ because $\Gamma$ is folded in both orientations, so $\tau_w$ is a partial injection on the $N$-element set $V(\Gamma)$ and any returning orbit of $v$ under $\tau_w$ is a pure cycle of some least period $t_v(w)\in\{1,\dots,N\}$ whose returning exponents are precisely the multiples of $t_v(w)$.

Rotation transports the returning vertex. If $w=xy$ and $t_v(w)=t$, put $v'=\tau_x(v)$. Then $(yx)^t$ returns at $v'$. For $1\le j<t$, a return of $(yx)^j$ there would give $\tau_x(\tau_w^j(v))=\tau_x(v)$ along the original repeated walk, contradicting injectivity. Rotating back gives the converse existence with the same least period. Neither the vertex nor its distance from $o$ need be preserved. For $\langle ab\rangle$, $ab$ returns at $o$, but $ba$ returns only at the other vertex.

For the lower bound in~\eqref{eq:profile-formula}, let $e\in\Aut(F)$ satisfy $e(u^m)\in H$. Since $u\neq1$, write $\red(e(u))=c w\inv{c}$ with $w\in\mathcal{C}(u)$ nonempty and cyclically reduced. Because $w^m$ is freely reduced with the same first and last letters as $w$, the word $c w^m\inv{c}$ is freely reduced as written and has length $|e(u^m)|=m|w|+2|c|$. Reading the reduced based loop $c w^m\inv{c}\in H$ in $\Gamma$ from $o$ reaches some vertex $v\in V(\Gamma)$ after $c$ (so $|c|\ge d_\Gamma(v)$) and some vertex $v'$ after $c w^m$, from which $\inv{c}$ leads to $o$. Reversing the suffix $\inv{c}$ gives a path labeled $c$ from $o$ to $v'$; by determinism of $\Gamma$ from $o$, $v'=v$. Thus $(\tau_w)^m(v)=v$, so $t=t_v(w)$ is defined, divides $m$, and satisfies $|e(u^m)|=m|w|+2|c|\ge m\,\ell_{u,H}(v,t)+2\,d_\Gamma(v)$.

Conversely, suppose $v\in V(\Gamma)$, $t\mid m$, and $w\in\mathcal{C}(u)$ satisfies $t_v(w)=t$ and $|w|=\ell_{u,H}(v,t)$. Choose $e_1\in\Aut(F)$ with $\red(e_1(u))=w$, and let $b\in\mathcal{R}_X$ label a shortest path in $\Gamma$ from $o$ to $v$ ($|b|=d_\Gamma(v)$). Because $(\tau_w)^m(v)=v$, the closed walk $b w^m\inv{b}$ at $o$ in $\Gamma$ represents an element of $H$. Setting $e_2=\conj_b\circ e_1\in\Aut(F)$, we have $e_2(u^m)=b w^m b^{-1}\in H$ and $|e_2(u^m)|=|\red(b w^m\inv{b})|\le m|w|+2|b|=m\,\ell_{u,H}(v,t)+2\,d_\Gamma(v)$. Combining both inequalities establishes~\eqref{eq:profile-formula}.

On a fixed residue class of $m$ modulo $\lcm(1,\dots,N)$, the set of divisors $t\in\{1,\dots,N\}$ of $m$ is constant. If all eligible $\ell_{u,H}(v,t)$ are $\infty$, then $L_{u,H}(m)=\infty$ on that class. Otherwise let $(a_*,2d_*)$ be lexicographically minimal among the finite pairs $(\ell_{u,H}(v,t),2d_\Gamma(v))$ with $t\mid m$. Every rival pair $(a,2d)$ has integer slope $a\ge a_*$ and intercept $0\le 2d\le 2R_\Gamma$; if $a=a_*$ then $2d\ge 2d_*$, while if $a>a_*$ then $a-a_*\ge1$. In this latter case, for all $m\ge 2R_\Gamma$ one has $(a m+2d)-(a_* m+2d_*)\ge m-2R_\Gamma\ge0$ (strictly positive for $m>2R_\Gamma$).

Finally, given $e_0(u^s)\in H$ with $K=|e_0(u^s)|$, any multiple $m=q s$ ($q\ge1$) satisfies $L_{u,H}(m)\le |e_0(u^s)^q|\le q K=(m/s)K$. Hence no word $w\in\mathcal{C}(u)$ with $|w|>\lfloor K/s\rfloor$ can improve or tie this upper bound on multiples of $s$. Enumerate all cyclically reduced words $w\in\mathcal{R}_X$ of length at most $\lfloor K/s\rfloor$, retain those in $\mathcal{C}(u)$ using Whitehead's conjugacy-class algorithm~\cite[\S1 and Theorem~3.3]{dicks-2017}, and record $(|w|,2d_\Gamma(v),t_v(w))$ across all $v\in V(\Gamma)$ with a return to obtain a finite exact formula on $s\ZZ_{\ge1}$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:oracle}]
Given an algorithm producing a finite description of $L_{u,H}$, evaluating $L_{u,H}(1)<\infty$ decides $\problem((u),H)$ (and $u=1$ is always in $H$). Conversely, given an F39(a) oracle on $(F,H)$, query $\problem((u^t),H)$ for each $1\le t\le N=|V(\Gamma(H))|$. For every $t$ answering yes, recover an explicit witness $e_t(u^t)\in H$ by enumerating $\Aut(F)$, and compute the finite table of Theorem~\ref{thm:profile} on $t\ZZ_{\ge1}$. By~\eqref{eq:profile-formula}, every $m\ge1$ with $L_{u,H}(m)<\infty$ admits some period $t\in\{1,\dots,N\}$ dividing $m$ (for which $L_{u,H}(t)<\infty$), so taking the minimum over the computed tables for successful $t\mid m$ (and $\infty$ if none divides $m$) determines $L_{u,H}$ completely. A single witness at $s=1$ already covers $1\cdot\ZZ_{\ge1}=\ZZ_{\ge1}$.
\end{proof}

\begin{example}[Period and stem intercept in rank two]\label{ex:stem}
In $F(a,b)$, take $u=a$ and $H=\langle b a^3\inv{b}\rangle$, whose Stallings graph has $N=4$ vertices (a stem of length~$1$ labeled $b$ attached to a $3$-cycle labeled $a^3$). Every automorphic image of $a$ is primitive in $F(a,b)$ and thus has primitive abelianization in $\ZZ^2$, whereas $\ab(H)=3\ZZ\oplus 0$. If $e(a^m)\in H$ then the second coordinate of $\ab(e(a))$ vanishes, so the first is $\pm1$. Thus $3\mid m$ and comparison of the first coordinate forces $e(a^m)=b a^{\pm m}\inv{b}$ of length $m+2$. For $3\mid m$, $\conj_b$ realizes the positive sign, and precomposing it with the inversion of $a$ fixing $b$ realizes the negative sign. Thus $L_{a,H}(m)=m+2$ if $3\mid m$ and $\infty$ otherwise, showing that both divisibility periods and stem intercepts occur.
\end{example}

\subsection{The exact rank-three gap on \texorpdfstring{$D_3$}{D3}}\label{subsec:exact-gap}

In $F=F(a,b,c)$, take $D_3$ from~\eqref{eq:D3-def} and $y,g$ from~\eqref{eq:y-g-def}. By Proposition~\ref{prop:hierarchy}(3) at $k=3$, $\Gamma(D_3)$ has $N=41$ vertices, $45$ unoriented edges, and radius $R_{\Gamma(D_3)}=10$ (distance~$1$ along $\inv{a}$ or $\inv{b}$ from $o$ to the attachment vertex of the length-$18$ loop $W_P$ or $W_Q$, plus $9$ to its midpoint). Before invoking the full length-$45$ sublevel certificate, we record the short two-check lower bound that already refutes additive overhead.

\begin{proposition}[Direct exclusion of cyclic length $35$]\label{prop:gap}
For every integer $m\ge2$, one has $|y^m|=35m$ and $36m\le L_{y,D_3}(m)\le 45m$.
\end{proposition}

\begin{proof}
Let $\alpha\in\Aut(F(a,b,c))$ fix $a,b$ and send $c\mapsto\inv{a}^3 c a^3$, and put $e_0=\conj_{a^2}\circ\alpha\in\Aut(F(a,b,c))$. Since $\alpha(b^3 c^3)=b^3\inv{a}^3 c^3 a^3$ and $\alpha(b^2 a^3 c^2)=b^2 c^2 a^3$, direct cancellation gives $e_0(y)=a^2\cdot a(b^3\inv{a}^3 c^3 a^3)^2\inv{a}(b^2 c^2 a^3)^3\cdot\inv{a}^2=(a^3 b^3\inv{a}^3 c^3)^2 P^3=g\in D_3$, so $|e_0(y^m)|=|g^m|=45m$ for all $m\ge1$.

For the lower bound, first apply all $6\cdot 16=96$ cyclic Whitehead cuts ($p\in\Sigma_X$, $S=\{p\}\cup S_0$ with $S_0\subseteq\Sigma_X\setminus\{p,\inv{p}\}$, fix $p^{\pm1}$ and apply $x\mapsto p^{[x\in S]}x p^{-[\inv{x}\in S]}$ to the remaining letters, followed by free and cyclic reduction) to $y$: $84$ cuts strictly increase cyclic length and $12$ preserve length~$35$, each yielding a cyclic rotation of $y$. Because signed permutations conjugate the $96$ cuts to themselves, Whitehead's cyclic peak-reduction theorem~\cite[\S1 and Theorem~3.3]{dicks-2017} implies that $y$ has minimum cyclic length in $\mathcal{C}(y)$ and every element of $\mathcal{C}(y)$ of length~$35$ is a cyclic rotation of one of the $3!\,2^3=48$ signed permutations of $y$. Second, read all $48$ signed permutations of $y$ from each of the $41$ vertices of $\Gamma(D_3)$: all $48\cdot 41=1{,}968$ walks fail before completion. If $m\ge2$ and $e(y^m)\in D_3$, write $\red(e(y))=c w\inv{c}$ with $w\in\mathcal{C}(y)$; then $\red(e(y^m))=c w^m\inv{c}\in D_3$ contains $w^2$ as a factor. If $|w|=35$, $w^2$ would contain an unrotated signed permutation of $y$ readable from some vertex of $\Gamma(D_3)$, a contradiction. Hence $|w|\ge36$ and $|e(y^m)|=m|w|+2|c|\ge 36m$.
\end{proof}

\begin{table}[ht]
\centering
\caption{Distribution by length of the cyclic Whitehead sublevel $\mathcal{O}_{\le45}(y)$ in $F(a,b,c)$: canonical representatives modulo cyclic rotation and the $48$ signed permutations (listed in Table~\ref{tab:reps}), total oriented cyclic words, and oriented cyclic words admitting a periodic return at any of the $41$ vertices of $\Gamma(D_3)$.}\label{tab:sublevel}
\footnotesize
\setlength{\tabcolsep}{3.8pt}
\begin{tabular}{@{}lrrrrrrrrrrr@{}}
\toprule
Cyclic length & 35 & 36 & 37 & 38 & 39 & 40 & 41 & 42 & 43 & 44 & 45 \\
\midrule
Canonical representatives & 1 & 0 & 1 & 0 & 2 & 2 & 7 & 2 & 7 & 8 & 16 \\
Oriented cyclic words & 48 & 0 & 48 & 0 & 96 & 96 & 336 & 96 & 336 & 384 & 768 \\
Admitting a return in $\Gamma(D_3)$ & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 2 \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[p]
\centering
\caption{The complete closed sublevel certificate of $46$ canonical cyclic representatives of $\mathcal{O}_{\le45}(y)$ modulo cyclic rotation and the $48$ signed permutations of $\{a,b,c\}$ (uppercase $A,B,C$ denote $\inv{a},\inv{b},\inv{c}$). Entry~1 ($35$) normalizes $y$; Entry~34 ($45$) normalizes both $g$ and $\sigma(g)$.}\label{tab:reps}
\scriptsize
\renewcommand{\arraystretch}{0.92}
\begin{tabular}{@{}rrl@{}}
\toprule
\# & Length & Canonical representative \\
\midrule
1 & 35 & \texttt{aaabbacccbbbcccbbbAccaaabbccaaabbcc} \\
2 & 37 & \texttt{aaabbccaacbbccaacbbccaaccbbbCaaacbbbC} \\
3 & 39 & \texttt{aaaabAccaBBBaccaBBBaccaBBBaaBAcccaaaccc} \\
4 & 39 & \texttt{aaaabbbaaabbbAcaaCCCabbaCCCabbaCCCabbAC} \\
5 & 40 & \texttt{aaaabccBABABaccBABABaccBABABaBAcccaaaccc} \\
6 & 40 & \texttt{aaabbbaaabbbcaaCACACbbaCACACbbaCACACbbAC} \\
7 & 41 & \texttt{aaabAbAbaabAbAbAcaaCCCbAbaCCCbAbaCCCbAbAC} \\
8 & 41 & \texttt{aaabAcAcBBBacAcBBBacAcBBBaaBAcAcAcaacAcAc} \\
9 & 41 & \texttt{aaabbAcccaaabbAcccaacabbbaaabbbaaCabbAccc} \\
10 & 41 & \texttt{aaabbbAAcccaabbbAAcccabbaccaabbaccaabbacc} \\
11 & 41 & \texttt{aaabbbAccaaabbbAccabaacccaaacccaBaabbbAcc} \\
12 & 41 & \texttt{aaabcbcBBaacbcBBaacbcBBaaBcbcbcbaaacbcbcb} \\
13 & 41 & \texttt{aaabcbcbcaaabcbcbcbaaBBcbcaaBBcbcaaBBcbcB} \\
14 & 42 & \texttt{aaaabbAcAcacbbAcAcacbbAcAcacAcbbbCaaacbbbC} \\
15 & 42 & \texttt{aaabbcBcBaacbcBcBaacbcBcBaacBcbbbCaaacbbbC} \\
16 & 43 & \texttt{aaaaabAAccaaBBBccaaBBBccaaBBBaaBAAcccaaaccc} \\
17 & 43 & \texttt{aaaaabbbaaabbbAAcaaCCCaabbCCCaabbCCCaabbAAC} \\
18 & 43 & \texttt{aaaabbAccaaaabbAccaaaabbcccabbbAcccabbbAAcc} \\
19 & 43 & \texttt{aaabbacBcBcbbcBcBcbbAcBcBaaabbcBcBaaabbcBcB} \\
20 & 43 & \texttt{aaabbcbcbcBaaabbcbcbcaaBcbcBaaBcbcBaaBcbcBB} \\
21 & 43 & \texttt{aaabcBcBcBBaaacBcbaabcBcbaabcBcbaabbcBcBcBB} \\
22 & 43 & \texttt{aaabcbcBBaaabcbcBBaaabcbcaBBcbcbcBBcbcbcABB} \\
23 & 44 & \texttt{aaaaabAccaBABABccaBABABccaBABABaBAAcccaaaccc} \\
24 & 44 & \texttt{aaaabbbaaabbbAcaaCACACabbCACACabbCACACabbAAC} \\
25 & 44 & \texttt{aaabAcccaBaaaccbAbabAccbAbabAccbAbabAbAcccaB} \\
26 & 44 & \texttt{aaabababccaaabababccabaaacccaaacccBaabababcc} \\
27 & 44 & \texttt{aaabaccABABABaaccABABABaaccABABABaBcccaaaccc} \\
28 & 44 & \texttt{aaabacccABaaabacccaBABccABaBABccABaBABccABAB} \\
29 & 44 & \texttt{aaabacccaaacccaaBccbababaaaccbababaaaccbabab} \\
30 & 44 & \texttt{aaabbbaaabcbbCBCBCBaabbCBCBCBaabbCBCBCBaaCbb} \\
31 & 45 & \texttt{aaaaabccBAABAABccBAABAABccBAABAABBAAcccaaaccc} \\
32 & 45 & \texttt{aaaabAAcAcaBBBcAcaBBBcAcaBBBaaBAAcAcAcaacAcAc} \\
33 & 45 & \texttt{aaaabAbAbaabAbAbAAcaaCCCabAbCCCabAbCCCabAbAAC} \\
34 & 45 & \texttt{aaaabbbAAAcccaaabbbAAAcccaabbccaaabbccaaabbcc} \\
35 & 45 & \texttt{aaaabccBACBACBacBACBACBacBACBACBaCBAcccaaaccc} \\
36 & 45 & \texttt{aaabAbAbaabAbAbAbcBaabCCCAbabCCCAbabCCCAbAbCB} \\
37 & 45 & \texttt{aaabAbAccaaabAbAccaaabAbcccbAbAbAcccbAbAbAAcc} \\
38 & 45 & \texttt{aaabAcccaBaaccabbaabAccabbaabAccabbaabbAcccaB} \\
39 & 45 & \texttt{aaababaacccbababacccbababccaaababaccaaababacc} \\
40 & 45 & \texttt{aaabacccABaaabacccaBBaccABaaBBaccABaaBBaccABB} \\
41 & 45 & \texttt{aaabbAcAcaaabbAcAcaaabbcAcAcbbbAcAcAcbbbAAcAc} \\
42 & 45 & \texttt{aaabbaacacacbbbacacacbbbcacaaabbacacaaabbacac} \\
43 & 45 & \texttt{aaabbbaaabbbcaaCAACAACbbCAACAACbbCAACAACbbAAC} \\
44 & 45 & \texttt{aaabcBABACCCBaBACCCBaBACCCBaabCBABABABaaBABAB} \\
45 & 45 & \texttt{aaabcBcBCCBaacBCCBaacBCCBaabCBcBcBcBaaacBcBcB} \\
46 & 45 & \texttt{aaabcbcbcaaabcbcbcbcBaabCCbcaabCCbcaabCCbcbCB} \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:exact}]
The automorphism in Proposition~\ref{prop:gap} sends $y$ to $g$. Since $\sigma(P)=Q$, both $g$ and $\sigma(g)$ lie in $D_3$. Each starts with eight signed cubes in $D_3$. Moving the first $j$ cubes to the end, $0\le j\le8$, conjugates inside $D_3$. Direct string comparison gives $18$ distinct rotations $\rot_{3j}(h)$ for $h\in\{g,\sigma(g)\}$. Each remains cyclically reduced and its $m$-th power has length $45m$. The first $45$ letters distinguish those powers.

It suffices by Theorem~\ref{thm:profile} to examine the oriented cyclic words $\mathcal O_{\le45}(y)$ in $\mathcal C(y)$ of length at most $45$, modulo rotation. Whitehead descent and connectivity of the minimum level~\cite[\S1 and Theorem~3.3]{dicks-2017}, going back to~\cite{whitehead-1936}, connect each to $[y]$ within this sublevel. For the additional quotient by signed permutations, rename pairs as $(a,A),(b,B),(c,C)$ in order of first encounter, mapping the first sign seen to lowercase and its inverse to uppercase. Take the ASCII-least such spelling over all rotations.

Table~\ref{tab:reps} certifies this finite search. Entry~1 normalizes $y$. For each of the $46$ rows apply all $96$ cuts, cyclically reduce and normalize. Every result of length at most $45$ lies in the table and every row is reachable from Entry~1. Expanding by all $48$ signed permutations gives $2{,}208$ distinct oriented cyclic classes (Table~\ref{tab:sublevel}). Use the full expansion for testing returns, since signed permutations need not preserve $D_3$. For each class trace one rotation from all $41$ vertices, using the transport rule in Section~\ref{subsec:profile-proof}. Only $[g]$ and $[\sigma(g)]$ admit returns, all of least period one and at length $45$.

Thus~\eqref{eq:profile-formula} gives $L_{y,D_3}(m)=45m$. For any minimizer with $\red(e(y))=c w\inv c$ and $w$ cyclically reduced, $45m=2|c|+m|w|$ forces $c=\varepsilon$ and $|w|=45$. Hence $w$ itself returns at $o$, since all returns have period one. Testing the $45$ rotations of each of $g,\sigma(g)$ at $o$ gives exactly the offsets $0,3,\ldots,24$ on each. This proves~\eqref{eq:18-minimizers}. The excess over $|y^m|$ equals $10m$, ruling out any uniform additive constant for $D_3$.
\end{proof}

\clearpage
\section{Verification and reproducibility}\label{sec:checks}

We separate the three layers of evidence associated with this revision so that human readers, referees, and downstream formalizers can audit each claim against its exact justification.

\subsection{Reproducing the finite certificate and regression controls}\label{subsec:repro}

The exhaustive finite steps entering Proposition~\ref{prop:gap} and Theorem~\ref{thm:exact} require only standard-library arithmetic on $F(a,b,c)$ and the $46$-row table printed in Table~\ref{tab:reps}, with zero external packages or network access:
\begin{enumerate}
  \item \emph{Compressed quotient verification.} Normalize $y$ and $g$ from~\eqref{eq:y-g-def} to match Entries~1 and~34 of Table~\ref{tab:reps}; apply all $96$ cyclic Whitehead cuts to each of the $46$ entries ($46\cdot 96=4{,}416$ transitions), verifying that every cyclic reduction of length at most $45$ normalizes into Table~\ref{tab:reps} and that breadth-first search from Entry~1 visits all $46$ entries; expand each entry under all $48$ signed permutations, construct $\Gamma(D_3)$ ($41$ vertices, $90$ directed edges), follow $\tau_w$ from every vertex up to $41$ iterates to confirm that only $[g]$ and $[\sigma(g)]$ admit returns (both with period $t=1$), and check all $45$ rotations of $g$ and $\sigma(g)$ at $o$ to recover the $18$ roots $\rot_{3j}(h)$.
  \item \emph{Independent unquotiented verification.} Fold the five generator words $(a^3,b^3,c^3,P^3,Q^3)$ directly over integer tuples $\{\pm1,\pm2,\pm3\}^*$ ($a,b,c$ positive in this order, inverses negative, lexicographically least integer rotation for each cyclic word) without quotienting by signed permutations, compute shortest-path distances from $o$ ($41$ vertices, $45$ edges, radius~$10$), run breadth-first search from the cyclic core of $y$ under the $96$ Whitehead cuts and inversion of $a$, interchange of $a,b$ and the cycle $\sigma$ keeping cyclic length at most $45$ ($2{,}208$ oriented cyclic words, $2{,}208\cdot 99=218{,}592$ transitions), confirm equality with the $48$-fold expansion of Table~\ref{tab:reps}, and evaluate $\min_v d_\Gamma(v)$ and least return periods along every cycle of every word to confirm the unique returning record $(|w|,2d,t)=(45,0,1)$ with multiplicity~$2$ for these representatives. With other representatives the distances may change. Always check the based rotations separately.
\end{enumerate}

Additional deterministic Python tests compared a concrete relative folding procedure with ordinary folding in $9{,}000$ cases in ranks two through six and tested $120$ basis completions, $120$ basis and $120$ simple-word shortening examples in each of ranks three and four, and $28$ subgroup graphs for $3\le k\le9$. These test particular instances. For example, the concrete folds do not implement the entire symbolic decision procedure. Other exploratory randomized checks reported during drafting are outside the retained evidence used here.

\subsection{Relationship to historical Lean 4 developments}\label{subsec:lean-scope}

We compared the following private Lean source statements and proof declarations. We did not rebuild these developments for this paper.
\begin{itemize}
  \item The Lean~4.37.1 companion \emph{Reduced free bases and primitivity blocking} (\texttt{FreeBasis}) treats reduced basis generation, regular intersection and deterministic table languages for lists of generator positions under one automorphism. Compare the higher-rank question in~\cite[\S5]{cef-2018} and the related detection problem in~\cite[Problem~5.1]{khos-2026} for factors of cyclically reduced primitive words. This covers the basis construction underlying Lemma~\ref{lem:gap}. General simple words need additional arguments.
  \item Lean~4.34.1 work includes the zero- and one-direction tuple cases (\texttt{Portfolio12Joint}, \texttt{Port27Zoom}), the parity example (\texttt{Portfolio12WordDeletion}), a single-word estimate in adapted coordinates (\texttt{Port27Global}) and a rank-three single-word test with two unrestricted directions (\texttt{Port27Union}). The fixed-coordinate window test and common conjugation estimate in \texttt{Port27Window} apply more generally, using input spelling lengths for the generator sum, which we take reduced. The ensuing decision there is for rank three and one input word. \texttt{Port27Zone} tests a supplied finite list of markings.
  \item Further single-word results concern supplied power coordinates and filters (\texttt{Port27PowerDecision}, \texttt{Port27OrbitFilter}). The weaker $[36m,45m]$ interval for $m\ge2$ in \texttt{Port27Stress} uses a supergroup test with $13$ live states and a rejecting sink. Its proof does not enumerate the $41$-vertex graph used here.
  \item We claim no complete formal verification of the simultaneous row bound and completion, the general relative fold reduction, the unknown-coordinate searches, the simultaneous filtered power result, the full hierarchy, or the profile and exact minimizers in Section~\ref{sec:lengths}.
\end{itemize}

\bibliographystyle{amsplain}
\bibliography{references}

\end{document}